\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\FF}{\mathbb{F}_2}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\bits}{\{0,1\}}
\newcommand{\vars}{\operatorname{var}}
\newcommand{\Models}{\operatorname{Mod}}
\newcommand{\Sols}{\operatorname{Sol}}
\newcommand{\BSol}{\operatorname{BSol}}
\newcommand{\LSol}{\operatorname{LSol}}
\newcommand{\Val}{\operatorname{Val}}
\newcommand{\Pairs}{\operatorname{Pairs}}
\newcommand{\Cand}{\operatorname{Cand}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\Comp}{\operatorname{Comp}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\cnt}{\operatorname{cnt}}
\newcommand{\lab}{\operatorname{lab}}
\newcommand{\wrd}{\operatorname{wd}}
\newcommand{\dig}{\operatorname{bit}}
\newcommand{\enc}{\operatorname{enc}}
\newcommand{\Pos}{\operatorname{pos}}
\newcommand{\act}{\operatorname{act}}
\newcommand{\cp}{\operatorname{cp}}
\newcommand{\Row}{\operatorname{row}}
\newcommand{\Col}{\operatorname{col}}
\newcommand{\Ph}{\operatorname{Ph}}
\newcommand{\exc}{\operatorname{exc}}
\newcommand{\Yes}{\operatorname{Yes}}
\newcommand{\AB}{\operatorname{AB}}
\newcommand{\Xcl}{\mathrm{X}}
\newcommand{\Ex}{\mathbb{E}}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\nb}[1]{\overline{#1}}
\newcommand{\ilog}[1]{\lfloor\log_2 #1\rfloor}
\newcommand{\sy}[1]{\mathsf{#1}}
\newcommand{\Alg}{\mathcal{A}}
\newcommand{\Rings}{\mathcal{R}}
\newcommand{\SysT}{\mathcal{S}}
\newcommand{\DA}{\mathcal{D}}
\newcommand{\Vsys}{\mathcal{V}}
\newcommand{\Sym}{\mathbb{S}}
\newcommand{\cc}{\mathbf{c}}
\newcommand{\rev}{633a31932faad568700f550d480778a43e3732c03c60942144e3a4dbc77ed9da}

\title{3-SAT under small-bias promises on the distribution of satisfying assignments}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{3-SAT under small-bias promises}

\hypersetup{
  pdftitle={3-SAT under small-bias promises on the distribution of satisfying assignments},
  pdfauthor={Yifeng Li},
  pdfsubject={Exact 3-CNF satisfiability under promises bounding the single and pairwise moments of a distribution on satisfying assignments: polynomial search for each fixed budget C = M beta, XP and W[1]-hard parameterised by C, quasi-polynomial at budget O(log M), NP-hard at budget M to the power eps, lower bounds on the exponent under the satisfiability hypothesis},
  pdfkeywords={satisfiability, exact 3-CNF, small-bias distributions, affine systems over GF(2), promise problems, parameterised complexity, W[1]-hardness, satisfiability hypothesis, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
An exact 3-CNF is a CNF formula in which every clause consists of exactly three literals on three
distinct variables, and a clause is satisfied, as usual, when at least one of its literals is true.
We study exact 3-CNF satisfiability under promises bounding the absolute degree-one and degree-two
Fourier moments of a distribution supported on satisfying assignments. The search algorithm requires
only the existence of a distribution with the prescribed biases. Our bias-hardness reductions
satisfy the corresponding promise for the uniform distribution on all models. If some such
distribution on the models of an exact 3-CNF with $M$ clauses has all these moments at most $C/M$
in absolute value, then some model has at most $3C$ clauses with exactly two true literals, and a
search procedure with an oracle for affine systems over $\FF$ finds a model with at most
$\sum_{j\le3C}\binom{3M}{j}$ oracle calls. For each fixed budget $C$, search is therefore polynomial
under this promise. Parameterised by the supplied integer bound $C$, both decision promise problems
lie in XP and are W[1]-hard. For every fixed $\Delta>0$, budget $\Delta\log_2(M+2)$ admits a
$2^{O_\Delta((\log M)^2)}$-time algorithm. A polynomial-time algorithm for any computable
non-decreasing unbounded allowance would imply FPT${}={}$W[1]. At budget $M^\varepsilon$,
satisfiability is NP-hard for every fixed $\varepsilon>0$. Under the satisfiability hypothesis of
Stearns and Hunt, no algorithm solves the budget problem in time
$2^{O(C^a+1)}(M+2)^{O(C^{1-\varepsilon}+1)}$ for fixed $a>0$ and $0<\varepsilon\le1$, and at budget
$\Delta\log_2(M+2)$ none runs in time $2^{O((\log M)^{2-\delta})}$ for fixed $\delta\in(0,2)$. From
binary Vector-Sum with an unrestricted number of columns and solution weight at most $k$, we
construct exact 3-CNFs in which every satisfying assignment has exactly $6k$ such clauses. The search guarantees
and the mathematical properties of the constructions are formalised in Lean~4, and the running-time
analysis is informal.
\end{abstract}


\section{Introduction}

Pairwise independent hashing over $\FF$ is a classical tool in the study of satisfiability, most
prominently in the isolation lemma of Valiant and Vazirani. Adding a random number of random linear
constraints over $\FF$ to a satisfiable CNF formula on $n$ variables leaves exactly one satisfying
assignment with probability at least $1/(4n)$ \cite[p.~87 and Theorem~2.4, p.~89]{ValiantVazirani1986},
the constraints can be expressed by a CNF formula of polynomial size with auxiliary variables whose
models correspond bijectively to the solutions \cite[Lemma~2.1, p.~88]{ValiantVazirani1986}, and the
argument rests on universal hashing \cite{CarterWegman1979} \cite[p.~87]{ValiantVazirani1986}. For
NP-complete problems, search reduces to decision by self-reducibility
\cite[Section~1]{BellareGoldwasser1994}. The search procedure of this paper uses no oracle for
satisfiability, only one that solves affine systems over $\FF$, and pairwise independence enters as
a hypothesis on a distribution supported on the satisfying assignments of a given formula.

We work with \emph{exact 3-CNFs}, CNF formulas in which every clause consists of exactly three
literals on three distinct variables. These are the E3-CNF formulas of H{\aa}stad
\cite[Definition~2.3, p.~804]{Hastad2001} with distinct variables in each clause. The name refers to
the shape of the clauses, and the problem is ordinary satisfiability, where a clause is satisfied
when at least one of its literals is true. It should not be confused with exact satisfiability,
where exactly one literal of every clause must be true
\cite{DahllofJonssonBeigel2004,ByskovMadsenSkjernaa2005}. A clause of an exact 3-CNF is satisfied by
an assignment if and only if one, two or three of its literals are true. The assignments with an
odd number of true literals form the solution set of one affine equation, and every solution of
this equation satisfies the clause, a fact behind H{\aa}stad's encoding of parity equations by
clauses \cite[proof of Theorem~6.1, p.~831]{Hastad2001}. The remaining satisfying patterns, with
exactly two true literals, form after negation of all literals the one-in-three relation, whose
satisfiability problem Schaefer proved NP-complete \cite[pp.~217--218]{Schaefer1978}. We call a
clause with exactly two true literals \emph{exceptional}.

Suppose that the models of an exact 3-CNF carry a distribution in which every variable is unbiased
and every two variables are independent. For a single clause, the probability of exactly two true
literals is then determined by the single and pairwise moments of its three variables, and it is
zero. Our first theorem makes this robust. Small single and pairwise biases force a model with few
exceptional clauses, and an algebraic search procedure finds a model by guessing the exceptional
clauses and solving one affine system for each guess. The other theorems give the limits. For every
computable non-decreasing unbounded function $f$, a polynomial-time algorithm under the promise
$\beta(F)\le f(M)/M$ would imply FPT${}={}$W[1].

\subsection{Main results}

The definitions are given in \cref{sec:defs}. For a CNF formula $F$ we write $\vars(F)$ for its set
of variables and $\Models(F)\subseteq\bits^{\vars(F)}$ for its set of models. A \emph{law} on the
models of $F$ is a probability distribution $\mu$ on $\bits^{\vars(F)}$ supported on $\Models(F)$,
and its bias $\beta(\mu)$ is the largest absolute value of a single moment $\Ex_\mu[(-1)^{x_i}]$ or
of a pairwise moment $\Ex_\mu[(-1)^{x_i\oplus x_j}]$ with $i\ne j$ (\cref{def:law}). The bias
$\beta(F)$ of $F$ is the bias of the uniform distribution on $\Models(F)$ if $F$ is satisfiable, and
$0$ if $F$ is unsatisfiable (\cref{def:bias}). An oracle for affine systems on a set $V$ is an
arbitrary map that assigns to every finite system of affine equations over $\FF$ on $V$ an
assignment or the symbol $\bot$, and it is admissible if it returns a solution of every solvable
system (\cref{def:oracle}). For $K\in\NN$ the procedure $\Alg_K$ evaluates the oracle on one affine
system $\SysT(F,T)$ for each candidate $T\in\Cand_K(F)$, a set of at most $K$ clauses each paired
with one of its literals, and it outputs the set $\Out_K(F,O)$ of oracle answers, restricted to
$\vars(F)$, that satisfy $F$ (\cref{def:alg}). The empty formula, with $M=0$, is an exact 3-CNF; it
is satisfiable and has bias $0$. Bias bounds such as $M^{-1+\varepsilon}$ are applied only for
$M\ge1$, and all reductions below produce formulas with at least one clause.

\begin{theorem}[search at bias $C/M$]\label{thm:search}
Let $V$ be a set, let $F$ be a CNF formula over $V$ with $M$ clauses, let $C\in\NN$, and let $O$
be an oracle for affine systems on $V$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item Every element of $\Out_{3C}(F,O)$ is a model of $F$.
\item If $F$ is an exact 3-CNF, then
\[
|\Cand_{3C}(F)|\le\sum_{j=0}^{3C}\binom{3M}{j}.
\]
If moreover $F$ admits a law with
biases at most $C/M$, read as $0$ when $M=0$, and $O$ is admissible, then
$\Out_{3C}(F,O)\ne\emptyset$.
\end{enumerate}
\end{theorem}

The procedure evaluates the oracle once per candidate, so (ii) bounds the number of oracle calls.
The formal statement bounds the number of candidates, and the identification with oracle calls rests
on this description of the procedure. The exact number of candidates is
$\sum_{j\le\min(3C,M)}\binom Mj3^j$ (\cref{prop:calls}). For a
real constant $\Delta\ge0$ in place of $C$ the same holds with $3C$ replaced by
$\lfloor3\Delta\rfloor$ (\cref{cor:real}), and the procedure finds a model of every exact 3-CNF
that has a model with at most $K$ exceptional clauses (\cref{lem:complete}). Part (i) holds for
every oracle, so the procedure never outputs a non-model. With Gaussian elimination as the oracle
and a direct enumeration of the candidates, the procedure runs in time $(M+1)^{O(C+1)}$
(\cref{rem:time}). By \cref{rem:uniform}, a satisfiable formula $F$ admits the law with biases at
most $\beta(F)$ given by the uniform distribution on its models, so the theorem applies whenever
$M\beta(F)\le C$.

The hardness results start from three source problems. A 3-CNF instance $H$ is a list of $m$
clauses of three literals over $n$ variables, with repetitions allowed (\cref{def:sat3}). A simple
graph $G$ on $[N]$ has a $k$-clique if some set of exactly $k$ of its vertices consists of pairwise
adjacent vertices. An instance $I=(d;\cc_0,\dots,\cc_{D-1};\tau)$ of binary Vector-Sum consists of
columns and a target in $\FF^d$, and for $k\in\NN$ we write $I\in\Yes(k)$ if the target is the sum
of at most $k$ columns (\cref{def:problems}). The maps $\Phi^{\mathrm{sat}}_a$,
$\Phi^{\mathrm{cl}}_a$, $\Phi^f$ and $\Psi$ of the following theorems are the explicit
constructions of \cref{def:frontends}.

\begin{theorem}[3-SAT at bias $M^{-1+\varepsilon}$]\label{thm:sat}
For every real $\varepsilon>0$ there is $a\in\NN$ such that for every 3-CNF instance $H$ with $m$
clauses the formula $F=\Phi^{\mathrm{sat}}_a(H)$, with $M=|F|$ clauses, has the following
properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The formula $F$ is an exact 3-CNF.
\item The formula $F$ is satisfiable if and only if $H$ is satisfiable.
\item Its bias satisfies $\beta(F)\le M^{-1+\varepsilon}$.
\item Its size satisfies $M\le2^{16+11a}(m+1)^{a+1}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[$k$-Clique at bias $\Delta\log_2(M+2)/M$]\label{thm:clique}
For every real $\Delta>0$ there is $a\in\NN$ such that for every $N\in\NN$, every simple graph $G$
on $[N]$ and every $k\in\NN$ the formula $F=\Phi^{\mathrm{cl}}_a(G,k)$, with $M=|F|$ clauses, has
the following properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The formula $F$ is an exact 3-CNF.
\item The formula $F$ is satisfiable if and only if $G$ has a $k$-clique.
\item Its bias satisfies $\beta(F)\le\Delta\log_2(M+2)/M$.
\item Its size satisfies $M\le2^{14+ak^2}(k^2+1)(N+1)^4$.
\end{enumerate}
\end{theorem}

\begin{theorem}[$k$-Clique at bias $f(M)/M$]\label{thm:slow}
Let $f:\NN\to\NN$ be non-decreasing and unbounded. There is a function $h:\NN\to\NN$ such that for
every $N\in\NN$, every simple graph $G$ on $[N]$ and every $k\in\NN$ the formula $F=\Phi^f(G,k)$,
with $M=|F|$ clauses, has the following properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The formula $F$ is an exact 3-CNF.
\item The formula $F$ is satisfiable if and only if $G$ has a $k$-clique.
\item Its bias satisfies $\beta(F)\le f(M)/M$.
\item Its size satisfies $M\le h(k)(N+1)^4$.
\end{enumerate}
\end{theorem}

The proofs supply $a=\lceil1/\varepsilon\rceil+1$ in \cref{thm:sat}, $a=\lceil2048/\Delta\rceil$ in
\cref{thm:clique}, and $h(k)=2^{14}(k^2+1)2^{\ilog{M^\ast_k}+1}$ in \cref{thm:slow}, where
$M^\ast_k$ is the least natural number at which $f$ takes a value at least $1024(k^2+1)$. The Lean
statements quantify $a$ and $h$ existentially. In all three theorems the bound on $\beta(F)$
restricts satisfiable formulas only, since unsatisfiable formulas have bias $0$ by definition. For
satisfiable $F$ it bounds the single and pairwise biases of the uniform distribution on
$\Models(F)$, so the formulas of \cref{thm:sat,thm:clique,thm:slow} satisfy the hypothesis of
\cref{cor:real} with the real constant $M^\varepsilon$, $\Delta\log_2(M+2)$ and $f(M)$
respectively. Hence $\Alg_K$ with $K=\lfloor3M^\varepsilon\rfloor$, $\lfloor3\Delta\log_2(M+2)\rfloor$
and $3f(M)$ finds a model of every satisfiable one.

The last theorem concerns exceptional clauses directly. For an assignment $x$ defined on a set
containing the variables of a formula $F$, the number $\exc_F(x)$ counts the clauses of $F$ with
exactly two true literals under $x$ (\cref{def:exc}).

\begin{theorem}[binary Vector-Sum with $6k$ exceptional clauses]\label{thm:vector}
For every instance $I=(d;\cc_0,\dots,\cc_{D-1};\tau)$ of binary Vector-Sum and every $k\in\NN$ the
formula $F=\Psi(I,k)$ has the following properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The formula $F$ is an exact 3-CNF.
\item The formula $F$ is satisfiable if and only if $I\in\Yes(k)$.
\item Every assignment of the base and phase variables of $\Vsys(I,k)$ that satisfies $F$ has
exactly $6k$ exceptional clauses.
\item Some assignment of these variables satisfies $F$ and has at most $6k$ exceptional clauses if
and only if $I\in\Yes(k)$.
\item Its size satisfies $|F|\le256(k+1)(D+2)(d+1)$.
\end{enumerate}
\end{theorem}

The base and phase variables of a compiled system are defined in \cref{def:compile}. The number of
exceptional clauses depends only on the values on $\vars(F)$. The theorem says nothing about the
biases of $F$.

The formal statements of \cref{thm:sat,thm:clique,thm:slow,thm:vector} are about the explicit maps
\texttt{reduceSAT}, \texttt{reduceClique}, \texttt{reduceSlow} and \texttt{reduceVec} defined in
the statement files of the batch, and only $a$ and $h$ are existentially quantified. They make no
claim about running time. \Cref{lem:time} supplies the running times, and \cref{sec:complexity}
derives the complexity consequences from the theorems together with this lemma.

For the complexity statements we use promise problems (\cref{def:promise}). For a budget $C\in\NN$
supplied with the formula, the NO instances are the pairs $(F,C)$ with $F$ an unsatisfiable exact
3-CNF. The YES instances are the pairs with $F$ satisfiable and $M\beta(F)\le C$ in the
\emph{uniform} version, and the pairs for which $F$ admits a law $\mu$ with $M\beta(\mu)\le C$ in the
\emph{law} version. Every YES instance of the uniform version is one of the law version
(\cref{rem:uniform}). The search procedure solves both promise problems. It does not decide
membership in either set of YES instances, which would require the biases of the input.

\begin{theorem}[the bias budget as a parameter]\label{thm:budget}
Both versions of the budget promise problem, parameterised by $C$, lie in XP and are W[1]-hard
under parameterised reductions (\cref{def:promise}). Consequently, an algorithm that solves either version in time $g(C)M^{O(1)}$
for a computable $g$ would give FPT${}={}$W[1].
\end{theorem}

\Cref{thm:budget} rests on \cref{thm:search}, on the following corollary of the compiler, which
is formalised, and on the construction-time \cref{lem:time}, which is not. The clique map at $a=0$
produces formulas satisfying the budget bound $M\beta(F)\le1024(k^2+1)$.

\begin{corollary}[budget of the clique map]\label{cor:budget}
For every $N\in\NN$, every simple graph $G$ on $[N]$ and every $k\in\NN$ the formula
$F=\Phi^{\mathrm{cl}}_0(G,k)=\Phi_{P_{G,k},4l}$ with $l=\ilog N+1$, which is the map of
\cref{def:frontends}(ii) at $a=0$, has the following properties, where $M=|F|$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The formula $F$ is an exact 3-CNF, and it is satisfiable if and only if $G$ has a clique with
exactly $k$ vertices.
\item Its size satisfies $M\le2^{14}(k^2+1)(N+1)^4$, and its bias satisfies
$M\beta(F)\le1024(k^2+1)$.
\item Every assignment of the base and phase variables of $\DA(P_{G,k},4l)$ that satisfies $F$ has
exactly $18k^2$ exceptional clauses.
\end{enumerate}
\end{corollary}

The exponential time hypothesis, which asserted that for some constant $c>0$ no algorithm decides
3-SAT on $n$ variables in time $2^{cn}$, was refuted in 2026
\cite{OpenAI2026,Anthropic2026,MazorPass2026}. We use instead the satisfiability hypothesis SH of
Stearns and Hunt \cite{StearnsHunt1990}, in the size formulation of the MIT Hardness Group
\cite[Lemma~2.1]{MIT2026}: for every $\varepsilon>0$, 3-SAT with $n$ variables and $m$ clauses has
no algorithm with running time $2^{O((n+m)^{1-\varepsilon})}$. The grouped encoding of
\cref{prop:grouped} packs an $m$-clause 3-CNF into $b$ constraints of width $3\lceil m/b\rceil$, and
the construction guarantees $M\beta(F)\le1024(b+1)$ and $M\le1024(b+1)2^{6\lceil m/b\rceil}$. Under
SH, for constants $a>0$ and $0<\varepsilon\le1$, no algorithm solves the budget promise problem in
time $2^{O(C^a+1)}(M+2)^{O(C^{1-\varepsilon}+1)}$ (\cref{cor:sh-budget}), and for fixed $\Delta>0$ and
$0<\delta<2$ no algorithm solves the promise problem with $M\beta(F)\le\Delta\log_2(M+2)$ in time
$2^{O((\log M)^{2-\delta})}$ (\cref{cor:sh-log}).

\subsection{What the theorems show}

The relevant quantity is the budget $M\beta(F)$, the bias measured in units of $1/M$. Bounded bias
budgets admit polynomial-time search, since \cref{thm:search} finds a model with $(M+1)^{O(C+1)}$
work (\cref{rem:time}). With the budget supplied as a parameter, both promise problems are W[1]-hard
and lie in XP (\cref{thm:budget}). For every computable non-decreasing unbounded allowance $f(M)$,
a polynomial-time algorithm under the promise $M\beta(F)\le f(M)$ would imply FPT${}={}$W[1]
(\cref{cor:hard}). Under SH the exponent of $M$ cannot be reduced from $O(C+1)$ to
$O(C^{1-\varepsilon}+1)$ for a fixed $\varepsilon\in(0,1]$ (\cref{cor:sh-budget}). The optimal dependence of the running-time exponent
on the budget remains open.

At budget $\Delta\log_2(M+2)$ the procedure decides satisfiability in quasi-polynomial time
$2^{O_\Delta((\log M)^2)}$ (\cref{rem:time}). The promise problem at this budget is therefore not
NP-hard under polynomial-time many-one reductions unless NP is contained in quasi-polynomial time,
and under SH the exponent $(\log M)^2$ cannot be replaced by $(\log M)^{2-\delta}$ for a fixed
$\delta\in(0,2)$ (\cref{cor:sh-log}). For fixed rational $\varepsilon>0$, at budget $M^\varepsilon$ the
procedure takes time $2^{O(M^\varepsilon\log M)}$, and for every fixed real $\varepsilon>0$ the
problem is NP-hard by \cref{thm:sat} (\cref{cor:hard}). For fixed rational $\varepsilon\in(0,1)$ and
fixed $\delta>0$, SH excludes a polynomial-time reduction from 3-SAT to this promise problem whose
output has $M\le c(n+m+1)^{1/\varepsilon-\delta}$ clauses, for a constant $c$, on all instances with
$n$ variables and $m$ clauses. Such an output has length at most $(n+m+2)^{c'}$ for a constant $c'$,
so composing the reduction with the procedure, which takes time
$(|F|+1)^{O(M^\varepsilon+1)}$, would decide 3-SAT in time
$2^{O((M^\varepsilon+1)\log_2(n+m+2))}$, which is $2^{O((n+m)^{1-\eta})}$ with
$\eta=\min\{\varepsilon\delta,1\}/2$ for $n+m\ge1$. The size bound of \cref{thm:sat} has degree
$a+1$ with $(a+1)\varepsilon\ge1+2\varepsilon$, in accordance with this.

The search procedure relies on its promise. On a satisfiable formula that violates it the procedure
may return nothing, although by \cref{thm:search}(i) it never returns a non-model. The questions
that remain open are stated in \cref{sec:open}.

\subsection{Relation to earlier work}\label{sec:related}

\paragraph{Pairwise independent distributions on satisfying assignments.}
The predicate $x_1\vee x_2\vee x_3$ supports a balanced pairwise independent distribution, the
uniform distribution on the assignments with an odd number of true literals. The predicate is
approximation resistant \cite[Theorem~6.1]{Hastad2001}, and by the theorem of Austrin and Mossel
every predicate that supports such a distribution is approximation resistant under the unique games
conjecture \cite[Theorem~1.1]{AustrinMossel2009}. Chan proved NP-hardness of approximation without
that conjecture for constraints given by balanced pairwise independent subgroups
\cite[Theorem~1.1]{Chan2016}. Austrin and H{\aa}stad showed that, under the unique games
conjecture, a predicate is useless, in the sense that even on almost satisfiable instances no
algorithm beats a random assignment for any other predicate of its choice, exactly when its
satisfying assignments support a balanced pairwise independent distribution
\cite{AustrinHastad2013}. These results concern a predicate, that is, the class of all formulas
built from it, while our hypothesis concerns the model set of a given formula. Austrin and
H{\aa}stad also characterise the sets that support a pairwise or higher independent distribution
with given marginals by convex hulls and by low-degree polynomials \cite[Theorem~3.2,
p.~10]{AustrinHastad2011}. For the set $\Models(F)$, independence on pairs and uniform marginals
this is the case $C=0$ of the hypothesis of \cref{thm:search}. In the terminology of Alon,
Goldreich, H{\aa}stad and Peralta our hypothesis says that a law on the models is $C/M$-biased with
respect to linear tests of size at most $2$ \cite[Definition~3]{AlonGoldreichHastadPeralta1992},
which is much weaker than the small-bias property of Naor and Naor \cite{NaorNaor1993}.

Unbiased single marginals alone do not help. Not-all-equal satisfiability of constraints
$\mathrm{NAE}(x,y,z)$ on variables is NP-complete by Schaefer's theorem
\cite[Theorem~2.1]{Schaefer1978}, and the model sets of not-all-equal constraints on literals are
closed under complementing all variables, so the uniform distribution on the models of every
satisfiable instance has all single biases $0$. A constraint $\mathrm{NAE}(x,x,x)$ makes the
instance unsatisfiable, and such an instance is replaced by a fixed unsatisfiable one. A constraint
with exactly two distinct variables says $x\ne y$ and is replaced, by the identity
$x\ne y\Leftrightarrow\mathrm{NAE}(x,y,z)\wedge\mathrm{NAE}(x,y,\neg z)$ with a fresh $z$, by
constraints on three distinct variables. Each constraint on three distinct variables expands into
two complementary clauses with the same model set. The
pairwise moments of these formulas are not controlled, and \cref{lem:expect} needs them. The
hypothesis must also speak about genuine distributions on genuine models. Locally consistent
balanced pairwise independent distributions exist even on unsatisfiable random 3-CNFs
\cite[Claim~4.2 and the proof of Theorem~4.3]{BenabbasGeorgiouMagenTulsiani2012}, see also
\cite[Theorem~12]{Schoenebeck2008} and \cite{Tulsiani2009}, so relaxations of this kind cannot
distinguish formulas that satisfy the hypothesis from unsatisfiable ones. In probabilistic
satisfiability one asks whether given probabilities of clauses are consistent with a common
distribution \cite{GeorgakopoulosKavvadiasPapadimitriou1988}. Here such a distribution is assumed
to exist, and an ordinary satisfying assignment is sought.

\paragraph{Robust satisfiability.}
The closest earlier line concerns formulas in which partial assignments extend to models. Gottlob
constructs formulas in which every assignment to a bounded number of variables extends to a
solution, and uses them to show that minimal constraint networks cannot be computed in polynomial time
unless P${}={}$NP
\cite{Gottlob2012}. Ham and Jackson prove that it is NP-complete to distinguish unsatisfiable
instances of 3-SAT from instances in which every assignment to two variables extends to a model
(\cite[Remark~31 and Theorem~32]{HamJackson2017} in the numbering of the arXiv version). Our
promise implies this extension property whenever $\beta(\mu)<1/3$, since every assignment to two
variables $x_i,x_j$ has probability
$\bigl(1\pm\Ex_\mu[\sigma(x_i)]\pm\Ex_\mu[\sigma(x_j)]\pm\Ex_\mu[\sigma(x_i)\sigma(x_j)]\bigr)/4
\ge(1-3\beta(\mu))/4$ under $\mu$, with the signs determined by the assignment. The present promise
replaces the qualitative extension property by quantitative control under one common
distribution, and at budget $C$ it makes the problem polynomial.

\paragraph{Promise satisfiability.}
In a promise constraint satisfaction problem, as set up by Brakensiek and Guruswami
\cite{BrakensiekGuruswami2018}, an instance is promised to be satisfiable for a stronger predicate,
and an assignment that satisfies a weaker predicate is sought. In the problems of Austrin,
Guruswami and H{\aa}stad a formula is promised to have an assignment that satisfies a stronger
condition on every clause, and a satisfying assignment is sought \cite{AustrinGuruswamiHastad2017}.
Austrin, H{\aa}stad and Martinsson call such problems Promise-SAT, where a $k$-CNF is promised to
have a satisfying assignment whose literal values on every clause lie in a stronger predicate $A$.
They show that Promise-SAT with the relaxation to ordinary satisfiability is tractable when some
non-empty parity of the literal values is constantly one on $A$, and their criterion for
promise-usefulness allows either constant after a change of the relaxation (Lemma~4.4 and
Theorem~4.12 in the arXiv version of \cite{AustrinHastadMartinsson2025}, where the lemmas of
Section~4.2 are described as folklore). For this parity-based algorithm with the direct OR
relaxation, the constant must be one. The
predicate $A=\{(a,a,b,c):a\vee b\vee c\}$ has a constant even parity on its first two coordinates,
and duplicating the first literal of every clause of a 3-CNF gives an NP-hard instance of the
corresponding Promise-SAT problem. In all these problems the promise concerns each clause
separately. A law with zero biases forces every clause to have an odd number of true literals in
every model of its support (\cref{lem:expect}). The resulting affine search problem is classical and
is covered by the odd-parity criterion for Promise-SAT. The parity equations of all clauses form an
affine system that this model solves, and every solution satisfies every clause, so one Gaussian
elimination finds a model, as in the affine case of Schaefer's theorem \cite[Theorem~2.1 and
p.~218]{Schaefer1978}. The existence of a model in which every clause has an odd number of true
literals is a weaker promise. The formula $(x\vee y\vee z)\wedge(x\vee y\vee w)$ has such models,
but every one of them has $z=w$, so a law supported on them has pairwise bias $1$ on $z$ and $w$, and
no law with zero biases exists. For $C\ge1$ our hypothesis is a promise on the whole distribution of
the models. It implies a promise of the odd-parity kind for all but at most $3C$ clauses, whose
exceptions the procedure enumerates, and the quantitative bound $3M\beta(\mu)$ on the expected
number of exceptions is the elementary observation behind \cref{thm:search}.

\paragraph{Affine formulas with few exceptions.}
Enumerating a bounded set of exceptional constraints and solving the rest by Gaussian elimination
places minimum-violation problems over $\FF$ in XP. Satisfying all but at most $K$ equations of a
system over $\FF$ with exactly three variables per equation is W[1]-hard, even when every variable
occurs in exactly three equations \cite[Theorem~1]{CrowstonGutinJonesYeo2013}, as is the
corresponding problem for systems whose equations have at most $r$ variables, for every $r\ge3$,
over every group with at least two elements
\cite[Theorem~44]{DabrowskiJonssonOrdyniakOsipovWahlstrom2025}. The dichotomy of Kim, Kratsch,
Pilipczuk and Wahlstr\"om classifies Boolean constraint languages by the parameterised complexity of
deleting few constraints, and it allows mandatory constraints
\cite[Theorem~1.1]{KimKratschPilipczukWahlstrom2025}. Deciding whether an exact 3-CNF has a model
with at most $K$ exceptional clauses is a restricted problem of this kind, with a mandatory clause
and a soft parity constraint on the same three literals, and the general dichotomy does not
immediately settle such a restricted family. Its W[1]-hardness follows from the theorem of
Crowston et al.\ by a short argument. Give every equation $\ell_i$ an error bit $s_i$, impose the
affine equations $\ell_i\oplus s_i$ by exception-free parity clauses with auxiliary variables, and
add the clause $s_i\vee u\vee\neg v$, where $u=v$ is enforced affinely. This clause is always
satisfied, and it is exceptional exactly when $s_i=1$. \Cref{cor:budget}(iii) gives the same
hardness from $k$-Clique. Every model of $\Phi^{\mathrm{cl}}_0(G,k)$ has exactly $18k^2$ exceptional
clauses, the formula is unsatisfiable when $G$ has no $k$-clique, and the map $(G,k)\mapsto
(\Phi^{\mathrm{cl}}_0(G,k),18k^2)$ is a parameterised reduction by \cref{lem:time}(iii).
\Cref{thm:vector} adds that NO instances of binary Vector-Sum are mapped to unsatisfiable formulas
and that every model has the same number $6k$ of exceptional clauses. Eriksson et al.\ decide quantified formulas consisting of clauses and affine equations in
time $O^*(2^K)$ when a clause-cover backdoor to affine formulas is given whose clauses contain $K$
variables in total \cite[Theorem~4.4]{ErikssonEtAl2026}. In \cref{thm:search} the deletion set is
unknown, and its size is bounded through the biases.

\paragraph{Parameterised sources.}
The problem $k$-Clique, which asks for a clique of exactly $k$ vertices, is W[1]-complete
\cite{DowneyFellows1995} \cite[Theorem~13.25]{CyganEtAl2015}. Chen, Huang, Kanj and Xia proved
under the exponential time hypothesis, which has since been refuted, that it has no algorithm with
running time $g(k)N^{o(k)}$ \cite{ChenHuangKanjXia2006} \cite[Theorem~14.21, p.~485]{CyganEtAl2015}. Binary Vector-Sum with solution weight at most $k$,
parameterised by $k$, is the maximum-likelihood decoding problem, which Downey, Fellows, Vardy and
Whittle proved W[1]-hard \cite{DowneyFellowsVardyWhittle1999}. Bhattacharyya, Gadekar, Ghoshal and
Saket state it in this form, asking for a solution with at most $k$ non-zero coordinates
\cite[Definition~1, p.~11:2]{BhattacharyyaGadekarGhoshalSaket2016}, and proved W[1]-hardness with
$O(k\log n)$ rows by a reduction from $k$-Clique \cite[Theorem~5,
p.~11:4]{BhattacharyyaGadekarGhoshalSaket2016}. Li, Lin and Liu proved under the exponential
time hypothesis that maximum-likelihood decoding over a fixed field has no algorithm with running
time $n^{o(k)}$ \cite[Theorem~23, p.~107:15]{LiLinLiu2024}. Their YES instances have exactly $k$
columns summing to the target and their NO instances have no set of at most $k$ such columns, so
this conditional bound concerned binary Vector-Sum with solution weight at most $k$. Parameterised reductions require
running time $g(k)|x|^{O(1)}$ for a computable $g$ \cite[Definition~13.1, p.~424]{CyganEtAl2015},
which is why \cref{lem:time} states the running times.

\paragraph{Encodings.}
Unary selectors with prefix indicators are the sequential counters of Sinz \cite{Sinz2005}, and
long parity constraints split into short ones with auxiliary variables are standard in the
encoding of parity constraints into clauses \cite{GwynneKullmann2014}. Partitioning the clauses
into groups and enumerating the satisfying assignments of each group in time exponential in the
group size appears in the proof of Proposition~8 of de Haan, Kanj and Szeider
\cite[p.~219]{deHaanKanjSzeider2015}, which merges the constraints of each group into one
constraint, and in the proof of Theorem~11 of Lin, Ren, Sun and Wang
\cite[p.~90:7]{LinRenSunWang2022}. The grouped encoding of \cref{prop:grouped} is of this kind, with
cyclic repetition filling short groups. What is distinctive here is
the interleaving of three copies in every ring, the guarded $3\times3$ arrays and the
double-address construction, which together control the moments of the auxiliary variables
themselves.

\paragraph{What is new.}
Each ingredient of \cref{thm:search} is elementary or standard. The parity property of clauses goes
back to H{\aa}stad's encoding, the affine search at $C=0$ is folklore and is covered by the
odd-parity criterion of Austrin, H{\aa}stad and Martinsson, and the enumeration of exceptions is the
natural XP approach. The new step is that biases at most $C/M$ force a model with at most $3C$
exceptional clauses (\cref{lem:sparsemodel}), which turns the bias promise into a bound on the
number of oracle calls. We found no previous complexity classification for exact 3-SAT under
quantitative bounds on the degree-one and degree-two moments of a common distribution supported on
its models. The reductions below control these moments under the uniform distribution, including on
auxiliary variables. The hardness of the
source problem of \cref{thm:vector} is due to Downey, Fellows, Vardy and Whittle, and the reduction
is routine. \Cref{thm:vector} adds the exact count of $6k$ exceptional clauses in every model.

\subsection{The proofs}

\paragraph{Search.}
Let a clause be satisfied, and let $\omega_i=1$ if its $i$-th literal is true and $\omega_i=-1$
otherwise. Twice the indicator of exactly two true literals equals
$\omega_1+\omega_2+\omega_3-\omega_1\omega_2-\omega_1\omega_3-\omega_2\omega_3$
(\cref{lem:identity}). Taking expectations under a law on the models bounds the probability that a
clause is exceptional by three times the bias (\cref{lem:expect}), so the expected number of
exceptional clauses is at most $3M\beta(\mu)\le3C$, and some model has at most $3C$
(\cref{lem:sparsemodel}). The candidate that lists these clauses with their false literals yields a
solvable affine system, and every solution of it satisfies $F$ (\cref{lem:complete}).

\paragraph{The compiler.}
All hardness results come from one compiler. A parity-gate system consists of parity equations over
symbols and of gates, each of which requires the parity of a list of symbols to vanish when its
activator is true (\cref{def:system}). Every symbol receives three copies, whose parity is its value.
Each equation becomes a ring of parity clauses with phase variables, written with the four-clause
encoding of H{\aa}stad, and each gate becomes a $3\times3$ array of gate bits with parity rings for
its rows and its last column and two clauses for each row (\cref{def:compile}). For a well-formed
system, satisfying assignments on the full compiled variable set correspond bijectively to base
solutions together with independent phase choices, and restriction to the occurring variables has
constant-size fibres. The solutions on the base variables lie over the logical solutions with
fibres of known size (\cref{lem:bsol,lem:fibre}). Copy and gate involutions control moments on base variables.
Independent phase flips cancel single-phase and cross-ring moments. A pair of phases on the same ring
reduces to an interval character, whose absolute expectation is bounded by the activation
probability of a gate or vanishes by a copy flip. If the system has a base solution, the bias of
the compiled formula is therefore at most the largest probability, over a uniformly random base
solution, that a gate is active, read as $0$ when there are no gates
(\cref{prop:moments,lem:bridge}). The rows of an active gate are $(0,0,1)$ or
$(1,1,1)$, and these give exactly six exceptional clauses, while every other clause has one or three
true literals (\cref{lem:excompile}).

\paragraph{The double-address system.}
A constraint system with $m$ constraints of width $w$ is encoded by giving each constraint two
addresses in $[2^e]$, written in unary with prefix indicators, whose labels modulo $2^w$ combine by
exclusive or into an allowed word that agrees with the assignment (\cref{def:da}). For $e\ge w$, and
when a valid pair exists, each address is uniformly distributed on $[2^e]$, so every gate is active with probability $2^{-e}$ and
the bias is at most $2^{-e}$, and for $e\ge2w$ the formula has at most $1024(m+1)2^e$ clauses
(\cref{prop:compiler}). Every model has exactly $18m$ exceptional clauses (\cref{prop:daexc}). The
theorems follow by choosing $e$. \Cref{thm:sat} takes $e$ of order $a\log_2 m$ for 3-CNF, and
\cref{thm:clique,thm:slow} take $e=4l+ak^2$ or $e=4l+\ilog{M^\ast_k}+1$ for a constraint system that
checks a $k$-clique with $k^2$ constraints on vertex names of $l=\ilog N+1$ bits.
\Cref{thm:vector} uses a direct system with one unary selector of a column, or of none, for each of
$k$ slots, and with exactly $k$ active gates in every logical solution. \Cref{cor:budget} is the case
$a=0$ of the clique map, and the grouped encoding of \cref{prop:grouped} is one constraint per group
of clauses with all locally satisfying words allowed.

\paragraph{Formal verification.}
\Cref{thm:search,thm:sat,thm:clique,thm:slow,thm:vector}, the compiler guarantees, the additional
search and bias bounds, the numerical gate counts, \cref{cor:budget} and \cref{prop:grouped} are
formalised in Lean~4. Several
intermediate consequences of formalised declarations are derived in the text, and \cref{sec:formal}
lists them. The running-time lemma and the complexity-class arguments of \cref{sec:complexity} are
informal. \Cref{thm:search,thm:sat,thm:clique,thm:slow,thm:vector}, \cref{prop:compiler,prop:daexc}
and the lemmas behind them form batch \texttt{B0004} of the repository \cite{clarelab2026math}, and
\cref{prop:grouped} forms batch \texttt{B0024} of the same repository. The other statements that
this paper adds are proved in the repository of this paper \cite{li2026math}, which imports the two
batches. \Cref{sec:formal} describes both parts, and \cref{app:lean} lists the Lean
declarations for each numbered statement.

\section{Definitions}\label{sec:defs}

We write $\NN=\{0,1,2,\dots\}$ and $[n]=\{0,1,\dots,n-1\}$. Truth values are $0$ and $1$, with
$1$ meaning true. The symbol $\oplus$ denotes addition in $\FF$, and $\nb b=1\oplus b$. We put
$\sigma(b)=(-1)^b$ for $b\in\bits$, so that $\sigma(b\oplus b')=\sigma(b)\sigma(b')$. For a statement
$\Pi$ the Iverson bracket $\ind{\Pi}$ is $1$ if $\Pi$ holds and $0$ otherwise. For $u\in\NN$ and
$t\in\NN$ we write $\dig_t(u)\in\bits$ for the $t$-th binary digit of $u$, so that
$u=\sum_t\dig_t(u)2^t$, and for $u,u'\in\NN$ the number $u\oplus u'$ is their bitwise exclusive or.
For an integer $Y\ge1$ let $\ilog Y$ be the largest $i$ with $2^i\le Y$, and put $\ilog0=0$. Then
\begin{equation}\label{eq:log}
Y<2^{\ilog Y+1}\le2(Y+1)\qquad\text{for all }Y\in\NN.
\end{equation}
For a finite sequence $\vec s=(s_1,\dots,s_q)$ and a map $\lambda$ into $\bits$ we write
$\lambda[\vec s]=\lambda(s_1)\oplus\dots\oplus\lambda(s_q)$, with $\lambda[\,]=0$. For a finite set
$U$ of variables and an assignment $y$ defined on $U$ we write $\chi_U(y)=\prod_{v\in U}\sigma(y(v))$.

\subsection{Formulas, laws and biases}

\begin{definition}[formulas]\label{def:cnf}
Let $V$ be a set of variables. A \emph{literal} is a pair $(v,\theta)\in V\times\bits$. It is
\emph{positive} if $\theta=1$ and \emph{negative} if $\theta=0$, and an assignment $x$ defined at
$v$ satisfies it if $x(v)=\theta$. A \emph{clause} is a finite set of literals, and a \emph{CNF
formula} over $V$ is a finite set $F$ of clauses. We write $|F|$ for the number of clauses,
$\vars(c)=\{v:(v,\theta)\in c\}$ and $\vars(F)=\bigcup_{c\in F}\vars(c)$. An assignment $x$ defined
on a set containing $\vars(F)$ satisfies $F$, written $x\models F$, if every clause of $F$ contains
a literal satisfied by $x$. This depends only on the restriction of $x$ to $\vars(F)$. The set of
\emph{models} of $F$ is $\Models(F)=\{x\in\bits^{\vars(F)}:x\models F\}$, and $F$ is
\emph{satisfiable} if $\Models(F)\ne\emptyset$. For a finite set $V'\supseteq\vars(F)$ we write
$\Sols_{V'}(F)=\{x\in\bits^{V'}:x\models F\}$.
\end{definition}

\begin{definition}[exact 3-CNF]\label{def:exact}
A CNF formula $F$ is an \emph{exact 3-CNF} if every clause of $F$ consists of exactly three
literals and the variables of these three literals are pairwise distinct.
\end{definition}

\begin{definition}[biases]\label{def:bias}
Let $F$ be a CNF formula and $i,j\in\vars(F)$. If $F$ is satisfiable put
\[
\beta_i(F)=\frac1{|\Models(F)|}\sum_{x\in\Models(F)}\sigma(x_i),\qquad
\beta_{ij}(F)=\frac1{|\Models(F)|}\sum_{x\in\Models(F)}\sigma(x_i)\sigma(x_j),
\]
and if $F$ is unsatisfiable put $\beta_i(F)=\beta_{ij}(F)=0$. The \emph{bias} of $F$ is
\[
\beta(F)=\max\Bigl(\{|\beta_i(F)|:i\in\vars(F)\}\cup\{|\beta_{ij}(F)|:i,j\in\vars(F),\ i\ne
j\}\Bigr),
\]
where the maximum of the empty set is $0$.
\end{definition}

For satisfiable $F$, the numbers $\beta_i(F)$ and $\beta_{ij}(F)$ are the expectations of
$(-1)^{x_i}$ and $(-1)^{x_i\oplus x_j}$ when $x$ is uniformly distributed on $\Models(F)$. Thus
$\beta(F)=0$ holds for a satisfiable formula if and only if, under the uniform distribution on its
models, every variable is uniformly distributed and every two distinct variables are independent.
The biases are uncentred moments. Every unsatisfiable formula has bias $0$ by
convention, so a bound on $\beta(F)$ restricts satisfiable formulas only.

\begin{definition}[laws]\label{def:law}
Let $F$ be a CNF formula. A \emph{law on the models of $F$} is a map $\mu:\bits^{\vars(F)}\to\RR$
with $\mu\ge0$, with $\mu(x)=0$ for $x\notin\Models(F)$ and with $\sum_x\mu(x)=1$. For
$g:\bits^{\vars(F)}\to\RR$ we write $\Ex_\mu[g]=\sum_x\mu(x)g(x)$. The bias of $\mu$ is
\[
\beta(\mu)=\max\Bigl(\{|\Ex_\mu[\sigma(x_i)]|:i\in\vars(F)\}\cup
\{|\Ex_\mu[\sigma(x_i)\sigma(x_j)]|:i,j\in\vars(F),\ i\ne j\}\Bigr),
\]
again with $\max\emptyset=0$. The formula $F$ \emph{admits a law with biases at most $\beta_0$} if
some law $\mu$ on the models of $F$ has $\beta(\mu)\le\beta_0$.
\end{definition}

\begin{remark}[not formalised]\label{rem:uniform}
If $F$ is satisfiable, the uniform distribution on $\Models(F)$ is a law with bias $\beta(F)$, so
$F$ admits a law with biases at most $\beta(F)$. This is immediate from the definitions and serves
only to compare \cref{thm:search} with the other main theorems.
\end{remark}

\begin{definition}[exceptional clauses]\label{def:exc}
For a clause $c$ and an assignment $x$ defined on $\vars(c)$ let $t_x(c)$ be the number of literals
of $c$ satisfied by $x$. For a CNF formula $F$ and an assignment $x$ defined on a set containing
$\vars(F)$, a clause $c\in F$ is \emph{exceptional} for $x$ if $t_x(c)=2$, and $\exc_F(x)$ is the
number of exceptional clauses of $F$ for $x$. It depends only on the restriction of $x$ to
$\vars(F)$.
\end{definition}

\subsection{Affine systems and the search procedure}

\begin{definition}[affine systems and oracles]\label{def:oracle}
An \emph{affine equation} over $\FF$ on a set $V$ is a pair $(X,b)$ with $X\subseteq V$ finite and
$b\in\bits$, and an assignment $y:V\to\bits$ satisfies it if $\bigoplus_{v\in X}y(v)=b$. An
\emph{affine system} is a finite set of affine equations, and it is \emph{solvable} if some
assignment satisfies all its equations. An \emph{oracle for affine systems on $V$} is an arbitrary
map $O$ that assigns to every affine system $\SysT$ either the symbol $\bot$ or an assignment
$O(\SysT)\in\bits^V$. The oracle is \emph{admissible} if for every solvable system $\SysT$ the value
$O(\SysT)$ is an assignment that satisfies $\SysT$. Nothing is required of $O$ on unsolvable
systems.
\end{definition}

\begin{definition}[the procedure $\Alg_K$]\label{def:alg}
Let $F$ be a CNF formula over $V$, let $K\in\NN$ and let $O$ be an oracle for affine systems on
$V$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item Let $\Pairs(F)=\{(c,\ell):c\in F,\ \ell\in c\}$.
\item The family $\Cand_K(F)$ of \emph{candidates} consists of the sets $T\subseteq\Pairs(F)$ with
$|T|\le K$ in which distinct elements have distinct first coordinates. For such $T$ let
$F_T=\{c:(c,\ell)\in T\text{ for some }\ell\}$.
\item For a clause $c$ let $\pi(c)=1$ if the number of negative literals of $c$ is even and
$\pi(c)=0$ otherwise.
\item For $T\in\Cand_K(F)$ the affine system $\SysT(F,T)$ consists of the equations
\begin{align*}
&(\{v\},\nb\theta)&&\text{for }(c,(v,\theta))\in T,\\
&(\{v\},\theta)&&\text{for }(c,\ell_0)\in T\text{ and }(v,\theta)\in c\text{ with }
(v,\theta)\ne\ell_0,\\
&(\vars(c),\pi(c))&&\text{for }c\in F\setminus F_T.
\end{align*}
\item The output of the procedure is
\[
\Out_K(F,O)=\bigl\{y|_{\vars(F)}:T\in\Cand_K(F),\ O(\SysT(F,T))=y\ne\bot,\ y\models F\bigr\}.
\]
\end{enumerate}
\end{definition}

The procedure evaluates $O$ once on $\SysT(F,T)$ for every candidate $T$, so it makes exactly
$|\Cand_K(F)|$ oracle calls. The formal definition is a union over the candidates, and this count of
calls refers to the implementation just described. Apart from the oracle calls it forms the systems $\SysT(F,T)$ and tests
whether the answers satisfy $F$. When $F$ is an exact 3-CNF, a candidate prescribes, for each clause
of $F_T$, one literal that is to be false and two that are to be true, and it asks every other clause
for an odd number of true literals (\cref{lem:exactclause}). For clauses with repeated variables the
equation $(\vars(c),\pi(c))$ loses multiplicities and has no such meaning.

\subsection{Source problems}

\begin{definition}[3-CNF instances]\label{def:sat3}
A \emph{3-CNF instance} is $H=(n;c_1,\dots,c_m)$ where every $c_i$ is a sequence
$((v_{i,0},\theta_{i,0}),(v_{i,1},\theta_{i,1}),(v_{i,2},\theta_{i,2}))$ of three literals over
$[n]$. Repetitions are allowed, both inside a clause and among the clauses. The instance $H$ is
satisfiable if some $x\in\bits^n$ has, for every $i$, some $t\in[3]$ with $x(v_{i,t})=\theta_{i,t}$.
\end{definition}

\begin{definition}[constraint systems]\label{def:csp}
A \emph{constraint system} is $P=(n,w;(\kappa_j,W_j)_{j\in[m]})$ with $n,w\in\NN$, scopes
$\kappa_j:[w]\to[n]$, possibly with repetitions, and finite sets $W_j\subseteq\NN$ of allowed
words. An assignment $x\in\bits^n$ satisfies the constraint $j$ if some $u\in W_j$ has $u<2^w$ and
$\dig_t(u)=x(\kappa_j(t))$ for all $t\in[w]$. The system $P$ is satisfiable if some $x$ satisfies
all constraints. We call $w$ the width and $m$ the number of constraints of $P$.
\end{definition}

\begin{definition}[$k$-Clique and binary Vector-Sum]\label{def:problems}
A simple graph $G$ on $[N]$ \emph{has a $k$-clique} if some set of exactly $k$ vertices consists
of pairwise adjacent vertices. An instance of binary Vector-Sum is
$I=(d;\cc_0,\dots,\cc_{D-1};\tau)$ with a finite sequence of columns $\cc_p\in\FF^d$, in which
repetitions are allowed, and a target $\tau\in\FF^d$. For $k\in\NN$ we write $I\in\Yes(k)$ if some
$S\subseteq[D]$ with $|S|\le k$ satisfies $\sum_{p\in S}\cc_p=\tau$.
\end{definition}

\subsection{Parity-gate systems and their compilation}

\begin{definition}[parity-gate systems]\label{def:system}
Let $\Sym$ be a finite set of symbols. A \emph{parity-gate system} $\Sigma=(E,\Gamma)$ over $\Sym$
consists of a finite sequence $E$ of \emph{equations} $(s_1,\dots,s_q;b)$ with $s_i\in\Sym$ and
$b\in\bits$, and a finite sequence $\Gamma$ of \emph{gates} $\gamma=(\act(\gamma);\vec s_\gamma)$
with an \emph{activator} $\act(\gamma)\in\Sym$ and a finite sequence $\vec s_\gamma$ of symbols. An
assignment $\lambda\in\bits^{\Sym}$ satisfies the equation $(s_1,\dots,s_q;b)$ if
$\lambda[s_1,\dots,s_q]=b$, and it satisfies $\gamma$ if $\lambda(\act(\gamma))=1$ implies
$\lambda[\vec s_\gamma]=0$. The gate $\gamma$ is \emph{active} under $\lambda$ if
$\lambda(\act(\gamma))=1$. Let $\LSol(\Sigma)$ be the set of assignments that satisfy all equations and
all gates. The system $\Sigma$ is \emph{well formed} if every equation has $q\ge1$ pairwise distinct
symbols and for every gate the symbols $\act(\gamma),\vec s_\gamma$ are pairwise distinct.
\end{definition}

\begin{definition}[rings]\label{def:ring}
Let $B$ be a set. A \emph{ring} over $B$ is $\rho=(g_0,\dots,g_{q-1};r)$ with $r\in\bits$ and
\emph{groups} $g_i=(g_i(0),g_i(1),g_i(2))\in B^3$. Its \emph{length} is $|\rho|=3q$. Every $j\in[|\rho|]$
is uniquely $j=i+q\nu$ with $i\in[q]$ and $\nu\in[3]$, and we put $\Pos_\rho(j)=g_i(\nu)$. The
positions thus list first the entries $g_i(0)$, then the entries $g_i(1)$, then the entries
$g_i(2)$. For $j\in[|\rho|]$ let $j^+=j+1\bmod |\rho|$, and let $r_\rho(j)=r$ if $j=|\rho|-1$ and
$r_\rho(j)=0$ otherwise. For variables $v_1,v_2,v_3$ and $r\in\bits$ let
\[
\Xcl(v_1,v_2,v_3;r)=\bigl\{\{(v_1,\nb{o_1}),(v_2,\nb{o_2}),(v_3,\nb{o_3})\}:o\in\bits^3,\
o_1\oplus o_2\oplus o_3\ne r\bigr\}.
\]
For $y\in\bits^B$ and $0\le j\le|\rho|$ let $\mathrm{pf}_\rho(y,j)=y[\Pos_\rho(0),\dots,\Pos_\rho(j-1)]$
be the parity of the first $j$ positions.
\end{definition}

The formula $\Xcl(v_1,v_2,v_3;r)$ is the encoding of a parity equation by four clauses that
H{\aa}stad uses in the proof of his Theorem~6.1 \cite[p.~831]{Hastad2001}.

\begin{definition}[compilation]\label{def:compile}
Let $\Sigma=(E,\Gamma)$ be a parity-gate system over $\Sym$. The \emph{base variables} are
\[
B_\Sigma=(\Sym\times[3])\sqcup([|\Gamma|]\times[3]\times[3]),
\]
where gates are indexed by their place in $\Gamma$, namely three \emph{copies} $(s,0),(s,1),(s,2)$ of every symbol and nine \emph{gate bits}
$z^\gamma_{i,j}$ with $i,j\in[3]$ for every gate. For $y\in\bits^{B_\Sigma}$ let
$\lambda_y(s)=y(s,0)\oplus y(s,1)\oplus y(s,2)$, and let $z^\gamma(y)\in\bits^{[3]\times[3]}$ be the
array $(y(z^\gamma_{i,j}))_{i,j}$ with row $i$ and column $j$. Put $\cp(s)=((s,0),(s,1),(s,2))$,
$\Row^\gamma_i=(z^\gamma_{i,0},z^\gamma_{i,1},z^\gamma_{i,2})$ and
$\Col^\gamma=(z^\gamma_{0,2},z^\gamma_{1,2},z^\gamma_{2,2})$. The ring list $\Rings_\Sigma$
consists of the ring $(\cp(s_1),\dots,\cp(s_q);b)$ for every equation $(s_1,\dots,s_q;b)$, and of
the three rings $(\Row^\gamma_i,\cp(\act(\gamma));0)$ with $i\in[3]$ and the \emph{column ring}
$(\Col^\gamma,\cp(\act(\gamma)),\cp(\vec s_\gamma);0)$ for every gate $\gamma$, where
$\cp(\vec s_\gamma)$ lists the triples $\cp(s)$ of the symbols of $\vec s_\gamma$ in order. Rings are indexed by their place in this list. The
\emph{phase variables} form the set
$\Ph_\Sigma=\{\varphi_{\rho,j}:\rho\in\Rings_\Sigma,\ j\in[|\rho|]\}$. The compiled formula
$\Comp(\Sigma)$ is the CNF formula over $B_\Sigma\sqcup\Ph_\Sigma$ that consists of the \emph{ring
clauses}
\[
\Xcl(\varphi_{\rho,j},\Pos_\rho(j),\varphi_{\rho,j^+};r_\rho(j))\qquad(\rho\in\Rings_\Sigma,\
j\in[|\rho|])
\]
and of the \emph{gate clauses} $z^\gamma_{i,0}\vee\neg z^\gamma_{i,1}\vee z^\gamma_{i,2}$ and
$\neg z^\gamma_{i,0}\vee z^\gamma_{i,1}\vee z^\gamma_{i,2}$ for $\gamma\in\Gamma$ and $i\in[3]$.
We write $\Sols(\Sigma)=\Sols_{B_\Sigma\sqcup\Ph_\Sigma}(\Comp(\Sigma))$ and let $\BSol(\Sigma)$
be the set of $y\in\bits^{B_\Sigma}$ that satisfy all gate clauses and have
$y[\Pos_\rho(0),\dots,\Pos_\rho(|\rho|-1)]=r$ for every ring $\rho=(\dots;r)$ of $\Rings_\Sigma$.
\end{definition}

\begin{definition}[gate condition]\label{def:GL}
For $z\in\bits^{[3]\times[3]}$ and $b,b'\in\bits$ the condition $\GL(z;b,b')$ means that every row
has parity $z_{i,0}\oplus z_{i,1}\oplus z_{i,2}=b$, that the last column has parity
$z_{0,2}\oplus z_{1,2}\oplus z_{2,2}=b\oplus b'$, and that every row satisfies the two clauses
$z_{i,0}\vee\neg z_{i,1}\vee z_{i,2}$ and $\neg z_{i,0}\vee z_{i,1}\vee z_{i,2}$. Let
$\cnt(b,b')$ be the number of $z$ with $\GL(z;b,b')$.
\end{definition}

\subsection{The double-address system}

\begin{definition}[double-address system]\label{def:da}
Let $P=(n,w;(\kappa_j,W_j)_{j\in[m]})$ be a constraint system and $e\in\NN$. Put $Q=2^e$ and
$L=2^w$, and let $\lab(p)=p\bmod L$ for $p\in[Q]$ and $\wrd(p,p')=\lab(p)\oplus\lab(p')$ for
$p,p'\in[Q]$, so that $\wrd(p,p')<L$. The symbols are $\sy{one}$, $\sy{src}_v$ for $v\in[n]$,
$\sy{sel}_{j,b,p}$ and $\sy{pre}_{j,b,p}$ for $j\in[m]$, $b\in\bits$ and $p\in[Q]$,
$\sy{bkt}_{j,b,u}$ for $u\in[L]$, and $\sy{look}_{j,u}$ for $u\in[L]$. The system $\DA(P,e)$ has
the following equations.
\begin{enumerate}[label=(E\arabic*),leftmargin=*]
\item The equation $(\sy{one};1)$.
\item For $j\in[m]$ and $b\in\bits$, the equations $(\sy{pre}_{j,b,0},\sy{sel}_{j,b,0};0)$ and
$(\sy{pre}_{j,b,p},\sy{pre}_{j,b,p-1},\sy{sel}_{j,b,p};0)$ for $1\le p<Q$.
\item For $j\in[m]$ and $b\in\bits$, the equation $(\sy{pre}_{j,b,Q-1},\sy{one};0)$.
\item For $j\in[m]$, $b\in\bits$ and $u\in[L]$, the equation that contains $\sy{bkt}_{j,b,u}$ and
the symbols $\sy{sel}_{j,b,p}$ for all $p\in[Q]$ with $\lab(p)=u$, with right-hand side $0$.
\item For $j\in[m]$ and $t\in[w]$, the equation that contains $\sy{src}_{\kappa_j(t)}$ and the
symbols $\sy{bkt}_{j,b,u}$ for all $b\in\bits$ and $u\in[L]$ with $\dig_t(u)=1$, with right-hand
side $0$.
\item For $j\in[m]$ and $u\in[L]$, the equation that contains $\sy{look}_{j,u}$ and the symbols
$\sy{bkt}_{j,1,u\oplus u'}$ for all $u'\in W_j\cap[L]$, with right-hand side $0$.
\end{enumerate}
Its gates are, for $j\in[m]$, the following.
\begin{enumerate}[label=(G\arabic*),leftmargin=*]
\item For $b\in\bits$, the gate $(\sy{sel}_{j,b,0};\,)$ with empty right-hand side, and the gates
$(\sy{sel}_{j,b,p};\sy{pre}_{j,b,p-1})$ for $1\le p<Q$.
\item For $p\in[Q]$, the gate $(\sy{sel}_{j,0,p};\sy{look}_{j,\lab(p)},\sy{one})$.
\end{enumerate}
In (E4) the symbols $\sy{sel}_{j,b,p}$ are listed in increasing order of $p$, in (E5) the symbols
$\sy{bkt}_{j,b,u}$ are listed with $b=0$ before $b=1$ and in increasing order of $u$, and in (E6) the
symbols are listed in increasing order of $u'$. This order fixes the rings of the compiled formula
and does not affect the meaning of the equations. We write $\Phi_{P,e}=\Comp(\DA(P,e))$. A pair $(x,A)$ with $x\in\bits^n$ and
$A=(A_j^0,A_j^1)_{j\in[m]}\in([Q]\times[Q])^m$ is \emph{valid} if for every $j$ the word
$\wrd(A_j^0,A_j^1)$ lies in $W_j$ and has $\dig_t(\wrd(A_j^0,A_j^1))=x(\kappa_j(t))$ for all
$t\in[w]$. Let $\Val(P,e)$ be the set of valid pairs, and let $\enc(x,A)\in\bits^{\Sym}$ be given by
\begin{gather*}
\sy{one}\mapsto1,\quad\sy{src}_v\mapsto x(v),\quad\sy{sel}_{j,b,p}\mapsto\ind{p=A_j^b},\quad
\sy{pre}_{j,b,p}\mapsto\ind{A_j^b\le p},\\
\sy{bkt}_{j,b,u}\mapsto\ind{\lab(A_j^b)=u},\quad
\sy{look}_{j,u}\mapsto\ind{u\oplus\lab(A_j^1)\in W_j}.
\end{gather*}
\end{definition}

The symbols $\sy{sel}_{j,b,p}$ and $\sy{pre}_{j,b,p}$ encode an address $A_j^b\in[Q]$ in unary and
by its prefix indicators. The two addresses of the constraint $j$ select a word through the
exclusive or of their labels. When $w\le e$ and a valid pair exists, each address is uniformly distributed on
$[Q]$ under the uniform distribution on valid pairs (\cref{lem:addr}), and this makes every gate active with
probability $1/Q$.

\subsection{Front ends}

\begin{definition}[front ends]\label{def:frontends}
The four maps of the main theorems are the following.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For a 3-CNF instance $H=(n;c_1,\dots,c_m)$ let $P_H=(n,3;(\kappa_i,W_i)_i)$ with
$\kappa_i(t)=v_{i,t}$, and let $W_i$ be the set of $u\in[8]$ with $\dig_t(u)=\theta_{i,t}$ for some
$t\in[3]$. For
$a\in\NN$ put $e^{\mathrm{sat}}_a(m)=6+a\bigl(\ilog{(1024(m+1))}+1\bigr)$ and
$\Phi^{\mathrm{sat}}_a(H)=\Phi_{P_H,e^{\mathrm{sat}}_a(m)}$.
\item For a simple graph $G$ on $[N]$ and $k\in\NN$ let $l=\ilog N+1$, so that $N<2^l$. The
constraint system $P_{G,k}$ has the $kl$ variables $(s,t)\in[k]\times[l]$, width $2l$, and one
constraint for every ordered pair $(s,s')\in[k]^2$. Its scope sends $t$ to $(s,t)$ for $t<l$ and to
$(s',t-l)$ for $l\le t<2l$, and its allowed words are $W_{s,s}=\{u+2^lu:u\in[N]\}$ and, for
$s\ne s'$, $W_{s,s'}=\{p+2^lp':p,p'\in[N]\text{ adjacent in }G\}$. For $a\in\NN$ put
$\Phi^{\mathrm{cl}}_a(G,k)=\Phi_{P_{G,k},\,4l+ak^2}$.
\item Let $f:\NN\to\NN$ be unbounded, so that $f$ takes values at least $c$ for every $c\in\NN$. Let
$f^-(c)$ be the least natural number at which $f$ takes a value at least $c$, and let
$\Phi^f(G,k)=\Phi_{P_{G,k},\,4l+\ilog{M^\ast_k}+1}$ with $M^\ast_k=f^-(1024(k^2+1))$.
\item For an instance $I=(d;\cc_0,\dots,\cc_{D-1};\tau)$ of binary Vector-Sum and $k\in\NN$ the
parity-gate system $\Vsys(I,k)$ has the symbols $\sy{one}$, $\sy{sel}_{\iota,p}$ and
$\sy{pre}_{\iota,p}$ for $\iota\in[k]$ and $p\in[D+1]$. Its equations are $(\sy{one};1)$, for every
$\iota$ the equations $(\sy{pre}_{\iota,0},\sy{sel}_{\iota,0};0)$,
$(\sy{pre}_{\iota,p},\sy{pre}_{\iota,p-1},\sy{sel}_{\iota,p};0)$ for $1\le p\le D$ and
$(\sy{pre}_{\iota,D},\sy{one};0)$, and for every $i\in[d]$ the equation that contains $\sy{one}$
and the symbols $\sy{sel}_{\iota,p+1}$ for all $\iota\in[k]$ and $p\in[D]$ with $\cc_p(i)=1$, with
right-hand side $\nb{\tau_i}$. The equations are listed in this order, with $\iota$, $p$ and $i$
increasing, and the equation of the row $i$ lists $\sy{one}$ first and then the symbols
$\sy{sel}_{\iota,p+1}$ with $\iota$ increasing and, for each $\iota$, $p$ increasing. Its gates are $(\sy{sel}_{\iota,0};\,)$ and
$(\sy{sel}_{\iota,p};\sy{pre}_{\iota,p-1})$ for $\iota\in[k]$ and $1\le p\le D$, listed with $\iota$
and, for each $\iota$, $p$ increasing. Put
$\Psi(I,k)=\Comp(\Vsys(I,k))$.
\end{enumerate}
\end{definition}

\section{The search procedure}\label{sec:search}

This section proves \cref{thm:search}. Throughout, $F$ is a CNF formula over a set $V$ and $O$ is
an oracle for affine systems on $V$.

\begin{lemma}[soundness]\label{lem:sound}
For every CNF formula $F$, every $K\in\NN$ and every oracle $O$, every element of $\Out_K(F,O)$ is
a model of $F$.
\end{lemma}

\begin{proof}
An element of $\Out_K(F,O)$ has the form $y|_{\vars(F)}$ with $y\models F$. Satisfaction of $F$
depends only on the values on $\vars(F)$, so $y|_{\vars(F)}\in\Models(F)$.
\end{proof}

\begin{lemma}[number of candidates]\label{lem:cand}
If $F$ is an exact 3-CNF with $M$ clauses, then $|\Pairs(F)|\le3M$ and
$|\Cand_K(F)|\le\sum_{j=0}^{K}\binom{3M}{j}$ for every $K\in\NN$.
\end{lemma}

\begin{proof}
The set $\Pairs(F)$ is the union over $c\in F$ of the sets $\{(c,\ell):\ell\in c\}$, each of which
has $|c|=3$ elements, so $|\Pairs(F)|\le3M$. Every candidate is a subset of $\Pairs(F)$ with at most
$K$ elements, so $\Cand_K(F)$ is contained in the union over $j\le K$ of the families of $j$-element
subsets of $\Pairs(F)$. Hence $|\Cand_K(F)|\le\sum_{j\le K}\binom{|\Pairs(F)|}{j}\le
\sum_{j\le K}\binom{3M}{j}$, because binomial coefficients are non-decreasing in the upper argument.
\end{proof}

The bound of \cref{lem:cand} is the one in the Lean statement. The number of candidates, which is
the number of oracle calls of $\Alg_K$, can also be given exactly.

\begin{proposition}[exact number of candidates]\label{prop:calls}
If $F$ is an exact 3-CNF with $M$ clauses, then for every $K\in\NN$
\[
|\Cand_K(F)|=\sum_{j=0}^{\min(K,M)}\binom Mj3^j.
\]
\end{proposition}

\begin{proof}
Send a candidate $T$ to the pair consisting of the set $F_T$ and the map that assigns to every
$c\in F_T$ the unique literal $\ell$ with $(c,\ell)\in T$. The literal is unique because distinct
elements of $T$ have distinct first coordinates, and for the same reason $|F_T|=|T|$. The
candidate $T$ consists of the pairs formed by each clause of $F_T$ and its assigned literal, so the
map is injective. Conversely, for every set $F'\subseteq F$ with $|F'|\le K$ and every choice of one
literal in each clause of $F'$, the pairs formed by these clauses and literals constitute a
candidate that is sent to this choice. Every clause has exactly three literals, so for each $j$
there are $\binom Mj$ sets $F'$ with $|F'|=j$ and $3^j$ choices on each of them, and $|F'|$ ranges over
$0,\dots,\min(K,M)$.
\end{proof}

\begin{lemma}[exact clauses]\label{lem:exactclause}
Let $c=\{(v_1,\theta_1),(v_2,\theta_2),(v_3,\theta_3)\}$ with $v_1,v_2,v_3$ pairwise distinct, and
let $y$ be defined on $\{v_1,v_2,v_3\}$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The assignment $y$ satisfies the equation $(\vars(c),\pi(c))$ if and only if $t_y(c)$ is
odd.
\item If $t_y(c)=2$, then exactly one literal of $c$ is not satisfied by $y$.
\item For every literal $\ell_0$ some $\ell\in c$ differs from $\ell_0$.
\item The number $t_y(c)$ is at most $3$, and $y$ satisfies $c$ if and only if $t_y(c)\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), a literal $(v,\theta)$ is satisfied exactly when $1+y(v)+\theta$ is odd. Let $\mathrm{neg}(c)$
be the number of negative literals of $c$, so that $\theta_1+\theta_2+\theta_3=3-\mathrm{neg}(c)$.
Summing over the three literals gives $t_y(c)\equiv y(v_1)+y(v_2)+y(v_3)+\mathrm{neg}(c)\pmod2$.
Hence $t_y(c)$ is odd if and only if $y(v_1)\oplus y(v_2)\oplus y(v_3)$ equals the parity of
$1+\mathrm{neg}(c)$, which is $\pi(c)$. For
(ii), the three literals are distinct because their variables are, so $t_y(c)=2$ leaves exactly
one unsatisfied literal. Part (iii) holds because $c$ has three elements, and (iv) is immediate.
\end{proof}

\begin{lemma}[clause identity]\label{lem:identity}
In the situation of \cref{lem:exactclause} let $\omega_i=\sigma(y(v_i))\sigma(\theta_i)$ for
$i=1,2,3$. If $y$ satisfies $c$, then
\[
2\cdot\ind{t_y(c)=2}=\omega_1+\omega_2+\omega_3-(\omega_1\omega_2+\omega_1\omega_3+\omega_2\omega_3).
\]
\end{lemma}

\begin{proof}
The number $\omega_i$ is $1$ if the $i$-th literal is satisfied and $-1$ otherwise. With
$t=t_y(c)$ we have $\omega_1+\omega_2+\omega_3=2t-3$ and, since $\omega_i^2=1$,
$\omega_1\omega_2+\omega_1\omega_3+\omega_2\omega_3=((2t-3)^2-3)/2$. For $t=1$, $t=2$ and $t=3$
the right-hand side equals $-1-(-1)=0$, $1-(-1)=2$ and $3-3=0$.
\end{proof}

\begin{lemma}[expected exceptional clauses]\label{lem:expect}
Let $F$ be an exact 3-CNF and $\mu$ a law on the models of $F$. Every clause $c\in F$ satisfies
\[
\Ex_\mu\bigl[\ind{t_x(c)=2}\bigr]\le3\beta(\mu).
\]
\end{lemma}

\begin{proof}
Write $c=\{(v_1,\theta_1),(v_2,\theta_2),(v_3,\theta_3)\}$, where $v_1,v_2,v_3\in\vars(F)$ are
pairwise distinct. If $\mu(x)\ne0$, then $x$ is a model and satisfies $c$, so \cref{lem:identity}
applies to every $x$ in the support of $\mu$. Multiplying the identity by $\mu(x)$ and summing over
$x$ gives
\[
2\,\Ex_\mu\bigl[\ind{t_x(c)=2}\bigr]=\sum_{i=1}^3\sigma(\theta_i)\Ex_\mu[\sigma(x_{v_i})]
-\sum_{1\le i<i'\le3}\sigma(\theta_i)\sigma(\theta_{i'})\Ex_\mu[\sigma(x_{v_i})\sigma(x_{v_{i'}})].
\]
Each of the six terms has absolute value at most $\beta(\mu)$, because the signs have absolute
value $1$. Hence the left-hand side is at most $6\beta(\mu)$.
\end{proof}

\begin{lemma}[a model with few exceptional clauses]\label{lem:sparsemodel}
Let $F$ be an exact 3-CNF with $M$ clauses and $C\in\NN$, and suppose that $F$ admits a law $\mu$
with $\beta(\mu)\le C/M$, read as $\beta(\mu)\le0$ if $M=0$. Then some $x\in\Models(F)$ has
$\exc_F(x)\le3C$.
\end{lemma}

\begin{proof}
Summing \cref{lem:expect} over the clauses and exchanging the sums gives
$\Ex_\mu[\exc_F(x)]\le3M\beta(\mu)\le3C$, and if $M=0$ the left-hand side is $0$. Suppose that every
model $x$ had $\exc_F(x)>3C$. Since $\sum_x\mu(x)=1$ and $\mu\ge0$, some $x_0$ has $\mu(x_0)>0$, and
$x_0$ is a model. Every $x$ with $\mu(x)\ne0$ is a model, so $\mu(x)\exc_F(x)\ge3C\mu(x)$ for all
$x$, with strict inequality at $x_0$. Summing gives $\Ex_\mu[\exc_F(x)]>3C$, a contradiction.
\end{proof}

\begin{lemma}[completeness]\label{lem:complete}
Let $F$ be an exact 3-CNF over $V$, let $K\in\NN$ and let $O$ be an admissible oracle. If some
$x\in\Models(F)$ has $\exc_F(x)\le K$, then $\Out_K(F,O)\ne\emptyset$.
\end{lemma}

\begin{proof}
For every exceptional clause $c$ of $x$ let $\ell_c$ be its unique unsatisfied literal
(\cref{lem:exactclause}(ii)), and let $T=\{(c,\ell_c):c\in F,\ t_x(c)=2\}$. Distinct elements of
$T$ have distinct first coordinates and $|T|=\exc_F(x)\le K$, so $T\in\Cand_K(F)$, and $F_T$ is the
set of exceptional clauses of $x$. Extend $x$ to $\bar x:V\to\bits$ by $0$ outside $\vars(F)$. We
check that $\bar x$ satisfies $\SysT(F,T)$. For $(c,\ell_c)\in T$ with $\ell_c=(v,\theta)$ the
literal is unsatisfied, so $\bar x(v)=\nb\theta$. For $(c,\ell_c)\in T$ and $(v,\theta)\in c$ with
$(v,\theta)\ne\ell_c$ the literal is satisfied, because $\ell_c$ is the only unsatisfied literal of
$c$, so $\bar x(v)=\theta$. For $c\in F\setminus F_T$ the assignment $x$ satisfies $c$ and
$t_x(c)\ne2$, so $t_x(c)\in\{1,3\}$ by \cref{lem:exactclause}(iv), and $\bar x$ satisfies
$(\vars(c),\pi(c))$ by \cref{lem:exactclause}(i).

Hence $\SysT(F,T)$ is solvable, and since $O$ is admissible, $y=O(\SysT(F,T))$ is an assignment that
satisfies $\SysT(F,T)$. We show $y\models F$. Let $c\in F$. If $c\in F_T$ with $(c,\ell_c)\in T$,
choose $\ell=(v,\theta)\in c$ with $\ell\ne\ell_c$ by \cref{lem:exactclause}(iii). The equation
$(\{v\},\theta)$ belongs to $\SysT(F,T)$, so $y(v)=\theta$ and $c$ is satisfied. If $c\notin F_T$,
then $y$ satisfies $(\vars(c),\pi(c))$, so $t_y(c)$ is odd, hence positive, and $c$ is satisfied.
Therefore $y|_{\vars(F)}\in\Out_K(F,O)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:search}]
Part (i) is \cref{lem:sound}. In part (ii) the bound on $|\Cand_{3C}(F)|$ is \cref{lem:cand} with
$K=3C$. If $F$ admits a law with biases at most $C/M$, then \cref{lem:sparsemodel} gives a model
with at most $3C$ exceptional clauses, and \cref{lem:complete} with $K=3C$ gives
$\Out_{3C}(F,O)\ne\emptyset$.
\end{proof}

The proof of \cref{lem:sparsemodel} uses no integrality of $C$, while the number of exceptional
clauses is an integer. For a real constant we write $\Delta$ in place of $C$.

\begin{corollary}[real bias constants]\label{cor:real}
Let $F$ be an exact 3-CNF over a set $V$ with $M$ clauses, let $\Delta\ge0$ be real, put $K=\lfloor3\Delta\rfloor$,
and let $O$ be an oracle for affine systems on $V$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item If $F$ admits a law with biases at most $\Delta/M$, read as $0$ if $M=0$, and $O$ is
admissible, then $\Out_K(F,O)\ne\emptyset$.
\item The number of candidates satisfies $|\Cand_K(F)|\le\sum_{j=0}^{K}\binom{3M}j$.
\end{enumerate}
\end{corollary}

\begin{proof}
For (i), the argument of \cref{lem:sparsemodel}, read with the real constant $\Delta$, gives a model
$x$ with $\exc_F(x)\le3\Delta$. Since $\exc_F(x)$ is an integer, $\exc_F(x)\le K$, and
\cref{lem:complete} gives $\Out_K(F,O)\ne\emptyset$. Part (ii) is \cref{lem:cand}.
\end{proof}

\begin{remark}[running time, not formalised]\label{rem:time}
Let $F$ be an exact 3-CNF, assume an ordinary finite encoding of $F$ in which the occurring
variables are renumbered densely and receive binary names, and include the reading of the input,
and of $K$ when $K$ is supplied in binary, in the running time. An admissible oracle can be realised
by Gaussian elimination over $\FF$ in polynomial time, and Gaussian elimination returns $\bot$ on
unsolvable systems. Each system $\SysT(F,T)$ for $T\in\Cand_K(F)$ has at most $M+2K$ equations, each
with at most three variables, on at most $3M$ variables, and each answer is checked against $F$ with
$O(M)$ word operations, that is, in time polynomial in $|F|$. Enumerating the candidates directly,
by choosing at most $\min(K,M)$ clauses and one literal in each, the procedure $\Alg_K$ therefore
runs in time $O(\log(K+2))+(|F|+1)^{O(1)}\sum_{j\le\min(K,M)}\binom Mj3^j\le
O(\log(K+2))+(|F|+1)^{O(K+1)}$, which is polynomial for each fixed $K$. Since $\sum_{j\le K}\binom{3M}j\le\sum_{j\le K}(3M)^j\le(3M+1)^K$, the number of oracle
calls in \cref{thm:search} is at most $(3M+1)^{3C}$.

Let $\beta_\ast:\NN\to[0,\infty)$, and suppose that an integer $K(M)\ge3M\beta_\ast(M)$ with
$K(M)=O(M\beta_\ast(M)+1)$ can be computed in time polynomial in $M$. On an exact 3-CNF $F$, run
$\Alg_{K(M)}$ with Gaussian elimination as the oracle, and answer yes if and only if the output is
non-empty. If $F$ admits a law $\mu$ with $\beta(\mu)\le\beta_\ast(M)$, which holds for satisfiable $F$
with $\beta(F)\le\beta_\ast(M)$ by \cref{rem:uniform}, then the argument of \cref{cor:real} with
$\Delta=M\beta_\ast(M)$ gives a model with at most
$\lfloor3\Delta\rfloor\le K(M)$ exceptional clauses, and \cref{lem:complete} shows that the output is
non-empty. If $F$ is unsatisfiable, the output is empty by \cref{lem:sound}. The running time is
$(|F|+1)^{O(M\beta_\ast(M)+1)}$. For $\beta_\ast(M)=\Delta\log_2(M+2)/M$ with fixed real $\Delta>0$, the
choice $K(M)=3\lceil\Delta\rceil\lceil\log_2(M+2)\rceil$ is computable and gives quasi-polynomial
time. For $\beta_\ast(M)=M^{-1+\varepsilon}$ with fixed rational $\varepsilon>0$, the choice
$K(M)=3\lceil M^\varepsilon\rceil$ is computable by integer root extraction and gives time
$2^{O(M^\varepsilon\log M)}$.
\end{remark}

\section{Compiling parity constraints with gates}\label{sec:compiler}

This section studies the compiled formula $\Comp(\Sigma)$ of a parity-gate system $\Sigma=(E,\Gamma)$
over $\Sym$. It describes the models through the assignments of the base variables and the
logical assignments $\lambda_y$, bounds the single and pairwise moments of the uniform distribution
on the models when gates are rarely active (\cref{prop:moments}), and counts the exceptional clauses
of every model (\cref{lem:excompile}).

\subsection{Rings and gates}

\begin{lemma}[parity clauses]\label{lem:xor}
Let $v_1,v_2,v_3$ be variables, $r\in\bits$ and $x$ an assignment defined on $\{v_1,v_2,v_3\}$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The assignment $x$ satisfies $\Xcl(v_1,v_2,v_3;r)$ if and only if
$x(v_1)\oplus x(v_2)\oplus x(v_3)=r$.
\item The formula $\Xcl(v_1,v_2,v_3;r)$ has at most four clauses, and if $v_1,v_2,v_3$ are pairwise
distinct, every clause of it consists of three literals on three distinct variables.
\item If $v_1,v_2,v_3$ are pairwise distinct and $x(v_1)\oplus x(v_2)\oplus x(v_3)=r$, then no
clause of $\Xcl(v_1,v_2,v_3;r)$ is exceptional for $x$.
\end{enumerate}
\end{lemma}

\begin{proof}
The clause indexed by $o$ is violated exactly when $(x(v_1),x(v_2),x(v_3))=o$, because its literal
on $v_i$ is satisfied if and only if $x(v_i)\ne o_i$. So $x$ satisfies $\Xcl(v_1,v_2,v_3;r)$ if and
only if $(x(v_1),x(v_2),x(v_3))$ is none of the triples whose parity differs from $r$, that is, if
and only if its parity is $r$, which gives (i). Four triples $o$ have $o_1\oplus o_2\oplus o_3\ne r$, which gives the first part of
(ii), and the second part is clear. For (iii), the number of satisfied literals of the clause
indexed by $o$ is the number of coordinates in which $(x(v_1),x(v_2),x(v_3))$ differs from $o$. The two
triples have different parities, so they differ in an odd number of coordinates, namely in $1$ or
$3$, never in $2$.
\end{proof}

\begin{lemma}[ring solutions]\label{lem:ring}
Let $\Rings$ be a finite list of rings over a set $B$, let the phase variables $\varphi_{\rho,j}$ be
as in \cref{def:compile}, and let $y\in\bits^B$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item Suppose that every ring of $\Rings$ has at least one group. An assignment $x=(y,\varphi)$ of $B$ and the phase variables satisfies all equations
$\varphi_{\rho,j}\oplus y(\Pos_\rho(j))\oplus\varphi_{\rho,j^+}=r_\rho(j)$ if and only if
$\mathrm{pf}_\rho(y,|\rho|)=r_\rho$ for every ring $\rho=(\dots;r_\rho)$ and some $\eta\in\bits^{\Rings}$ has
$\varphi_{\rho,j}=\eta_\rho\oplus \mathrm{pf}_\rho(y,j)$ for all $\rho$ and $j$. In this case $\eta$ is
unique, namely $\eta_\rho=\varphi_{\rho,0}$.
\item Every ring $\rho=(g_0,\dots,g_{q-1};r)$, including a ring with $q=0$, satisfies
$\mathrm{pf}_\rho(y,|\rho|)=\bigoplus_{i\in[q]}\bigl(y(g_i(0))\oplus y(g_i(1))\oplus y(g_i(2))\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i) fix $\rho$, so that $|\rho|\ge3$, and write $u_j=y(\Pos_\rho(j))$. For $j<|\rho|-1$ the
equation reads $\varphi_{\rho,j+1}=\varphi_{\rho,j}\oplus u_j$, and for $j=|\rho|-1$ it reads
$\varphi_{\rho,0}=\varphi_{\rho,|\rho|-1}\oplus u_{|\rho|-1}\oplus r_\rho$. If all equations hold, induction
on $j$ gives $\varphi_{\rho,j}=\varphi_{\rho,0}\oplus \mathrm{pf}_\rho(y,j)$ for $j\le |\rho|-1$, and the last
equation becomes $\varphi_{\rho,0}=\varphi_{\rho,0}\oplus \mathrm{pf}_\rho(y,|\rho|)\oplus r_\rho$, that is
$\mathrm{pf}_\rho(y,|\rho|)=r_\rho$. Conversely, suppose that $\mathrm{pf}_\rho(y,|\rho|)=r_\rho$ and
$\varphi_{\rho,j}=\eta_\rho\oplus \mathrm{pf}_\rho(y,j)$. The equations for $j<|\rho|-1$ hold because
$\mathrm{pf}_\rho(y,j+1)=\mathrm{pf}_\rho(y,j)\oplus u_j$, and the last one holds because
$\eta_\rho\oplus \mathrm{pf}_\rho(y,|\rho|-1)\oplus u_{|\rho|-1}\oplus r_\rho=\eta_\rho\oplus \mathrm{pf}_\rho(y,|\rho|)\oplus
r_\rho=\eta_\rho$. Uniqueness follows from $\mathrm{pf}_\rho(y,0)=0$. For (ii), the map
$(i,\nu)\mapsto i+q\nu$ is a bijection from $[q]\times[3]$ to $[|\rho|]$ with
$\Pos_\rho(i+q\nu)=g_i(\nu)$, so the parity over all positions is the parity over all entries of
all groups.
\end{proof}

\begin{lemma}[gate condition]\label{lem:gate}
The condition $\GL$ and the numbers $\cnt(b,b')$ have the following properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item If $b=0$, the row parities of $\GL(z;b,b')$ imply its clause conditions.
\item If $\GL(z;1,b')$ holds, every row of $z$ is $(0,0,1)$ or $(1,1,1)$, and $b'=0$.
\item The counts are $\cnt(0,0)=\cnt(0,1)=32$, $\cnt(1,0)=8$ and $\cnt(1,1)=0$. Exactly four
triples in $\bits^3$ have parity $0$, and exactly four have parity $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
The clause $z_{i,0}\vee\neg z_{i,1}\vee z_{i,2}$ is violated only by the row $(0,1,0)$, and the
clause $\neg z_{i,0}\vee z_{i,1}\vee z_{i,2}$ only by $(1,0,0)$. Both rows are odd, which gives
(i). The odd rows are $(1,0,0)$, $(0,1,0)$, $(0,0,1)$ and $(1,1,1)$, so under $\GL(z;1,b')$ every
row is $(0,0,1)$ or $(1,1,1)$. Then $z_{0,2}=z_{1,2}=z_{2,2}=1$, the column condition reads
$1=1\oplus b'$, and $b'=0$. This proves (ii) and $\cnt(1,1)=0$, and it gives $\cnt(1,0)=2^3=8$,
since every choice of the three rows in $\{(0,0,1),(1,1,1)\}$ satisfies $\GL(z;1,0)$. For $b=0$
every row is one of $(0,0,0)$, $(0,1,1)$, $(1,0,1)$ and $(1,1,0)$, the clause conditions hold by
(i), and two of these rows end with $0$ and two with $1$. Each of the four choices of
$(z_{0,2},z_{1,2},z_{2,2})$ with parity $b'$ has $2^3$ completions, so $\cnt(0,b')=32$. The last
assertion is clear.
\end{proof}

\begin{lemma}[base solutions]\label{lem:bsol}
Let $\Sigma=(E,\Gamma)$ be a parity-gate system.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item An assignment $y$ lies in $\BSol(\Sigma)$ if and only if $\lambda_y$ satisfies every equation
of $\Sigma$ and $\GL\bigl(z^\gamma(y);\lambda_y(\act(\gamma)),\lambda_y[\vec s_\gamma]\bigr)$ holds
for every gate $\gamma$.
\item If $\Sigma$ is well formed, then the map
\[
\Theta:\BSol(\Sigma)\times\bits^{\Rings_\Sigma}\to\Sols(\Sigma),\qquad
\Theta(y,\eta)=\bigl(y,(\eta_\rho\oplus \mathrm{pf}_\rho(y,j))_{\rho,j}\bigr)
\]
is a bijection with $\Theta(y,\eta)|_{B_\Sigma}=y$. Consequently, for every
$g:\bits^{B_\Sigma}\to\RR$,
\[
|\Sols(\Sigma)|=2^{|\Rings_\Sigma|}|\BSol(\Sigma)|,\qquad
\sum_{x\in\Sols(\Sigma)}g(x|_{B_\Sigma})=2^{|\Rings_\Sigma|}\sum_{y\in\BSol(\Sigma)}g(y).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), by \cref{lem:ring}(ii) the parity of the ring of an equation $(s_1,\dots,s_q;b)$ is
$\lambda_y(s_1)\oplus\dots\oplus\lambda_y(s_q)$, so its ring condition says that $\lambda_y$
satisfies the equation. For a gate $\gamma$ the ring condition of $(\Row^\gamma_i,\cp(\act(\gamma));0)$
says that row $i$ of $z^\gamma(y)$ has parity $\lambda_y(\act(\gamma))$, and that of the column ring
says that the last column has parity $\lambda_y(\act(\gamma))\oplus\lambda_y[\vec s_\gamma]$. The
gate clauses of $\gamma$ are the clause conditions of $\GL$. For (ii), by \cref{lem:xor}(i) an
assignment satisfies the ring clauses exactly when it satisfies the parity equations of
\cref{lem:ring}(i), and the gate clauses involve only base variables. So \cref{lem:ring}(i) says
that $x\in\Sols(\Sigma)$ if and only if $x=\Theta(y,\eta)$ with $y=x|_{B_\Sigma}\in\BSol(\Sigma)$
and a unique $\eta$. The two consequences follow because $\Theta$ is a bijection and the fibre of the projection
$x\mapsto x|_{B_\Sigma}$ from $\Sols(\Sigma)$ to $\BSol(\Sigma)$ over each $y$ consists of the
$2^{|\Rings_\Sigma|}$ elements $\Theta(y,\eta)$. Well-formed systems have rings with at least one group
by \cref{lem:ringstructure}, which is all that the argument uses.
\end{proof}

\begin{lemma}[fibres over logical assignments]\label{lem:fibre}
Let $\Sigma=(E,\Gamma)$ be a parity-gate system over $\Sym$ and let $\lambda\in\bits^{\Sym}$ satisfy
every equation of $\Sigma$. Then
\[
\bigl|\{y\in\BSol(\Sigma):\lambda_y=\lambda\}\bigr|=4^{|\Sym|}\prod_{\gamma\in\Gamma}
\cnt\bigl(\lambda(\act(\gamma)),\lambda[\vec s_\gamma]\bigr).
\]
Consequently the following hold.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The set $\{\lambda_y:y\in\BSol(\Sigma)\}$ equals $\LSol(\Sigma)$. In particular
$\BSol(\Sigma)\ne\emptyset$ if and only if $\LSol(\Sigma)\ne\emptyset$.
\item If some $\Omega$ equals $4^{|\Sym|}\prod_\gamma\cnt(\lambda(\act(\gamma)),\lambda[\vec s_\gamma])$
for every $\lambda\in\LSol(\Sigma)$, then every set $\mathcal P\subseteq\bits^{\Sym}$ satisfies
$|\{y\in\BSol(\Sigma):\lambda_y\in\mathcal P\}|=\Omega\cdot|\LSol(\Sigma)\cap\mathcal P|$.
\end{enumerate}
\end{lemma}

\begin{proof}
The base variables split into the copy triples $\cp(s)$ and the gate arrays $z^\gamma$. Since $\lambda$
satisfies the equations, \cref{lem:bsol}(i) shows that $y\in\BSol(\Sigma)$ with $\lambda_y=\lambda$ if
and only if every triple $\cp(s)$ has parity $\lambda(s)$, which allows four choices each by
\cref{lem:gate}(iii), and every array satisfies $\GL(z^\gamma;\lambda(\act(\gamma)),\lambda[\vec
s_\gamma])$, which allows $\cnt(\lambda(\act(\gamma)),\lambda[\vec s_\gamma])$ choices each, all
independently. This is the formula. For (i), let $y\in\BSol(\Sigma)$. Then $\lambda_y$ satisfies the
equations by \cref{lem:bsol}(i), and it satisfies every gate, because an active gate with
$\lambda_y[\vec s_\gamma]=1$ would require $\GL(z^\gamma(y);1,1)$, which is impossible by
\cref{lem:gate}(ii). Conversely, for $\lambda\in\LSol(\Sigma)$ every factor is $\cnt(0,\cdot)=32$ or,
for an active gate with $\lambda[\vec s_\gamma]=0$, $\cnt(1,0)=8$, so the fibre is non-empty. For
(ii), partition the set according to $\lambda_y$, which lies in $\LSol(\Sigma)\cap\mathcal P$ by
(i). Each part has $\Omega$ elements.
\end{proof}

\subsection{Moments of compiled formulas}

For $y\in\bits^{B_\Sigma}$ the variables of a set $U\subseteq B_\Sigma$ enter through $\chi_U(y)$.
The \emph{owner} of a copy $(s,\nu)$ is the symbol $s$, and the owner of a gate bit
$z^\gamma_{i,j}$ is the gate $\gamma$.

\begin{lemma}[copy flip]\label{lem:shareflip}
Let $U\subseteq B_\Sigma$, $s\in\Sym$ and $\nu_1\ne\nu_2$ with $(s,\nu_1)\in U$ and
$(s,\nu_2)\notin U$. Then $\sum_{y\in\BSol(\Sigma)}\chi_U(y)=0$.
\end{lemma}

\begin{proof}
Let $y'$ be $y$ with the values at $(s,\nu_1)$ and $(s,\nu_2)$ flipped. Then $\lambda_{y'}=\lambda_y$
and $z^\gamma(y')=z^\gamma(y)$ for all $\gamma$, so by \cref{lem:bsol}(i) the map $y\mapsto y'$ is
an involution of $\BSol(\Sigma)$. Exactly one flipped variable lies in $U$, so
$\chi_U(y')=-\chi_U(y)$, and the sum equals its own negative.
\end{proof}

\begin{lemma}[kernel]\label{lem:kernel}
Let $\mathcal K$ be the set of $\delta\in\bits^{[3]\times[3]}$ whose rows and whose last column have
parity $0$. For all $\alpha,\alpha'\in[3]\times[3]$ some $\delta\in\mathcal K$ has $\delta_\alpha=1$
and, if $\alpha'\ne\alpha$, also $\delta_{\alpha'}=0$.
\end{lemma}

\begin{proof}
For $i\in[3]$ let $Z_i$ have ones exactly at $(i,0)$ and $(i,1)$. For $i\ne i'$ and $\nu\in\{0,1\}$
let $Z^\nu_{i,i'}$ have ones exactly at $(i,\nu)$, $(i,2)$, $(i',\nu)$ and $(i',2)$. These arrays
lie in $\mathcal K$, since every row and the last column contain zero or two ones. Let
$\alpha=(i,j)$. If $j\in\{0,1\}$ and $\alpha'\ne(i,1-j)$, take $Z_i$. If $j\in\{0,1\}$ and
$\alpha'=(i,1-j)$, take $Z^j_{i,i'}$ for any $i'\ne i$. If $j=2$ and $\alpha'=(i,j')$ with
$j'\in\{0,1\}$, take $Z^{1-j'}_{i,i'}$ for any $i'\ne i$. If $j=2$ and $\alpha'$ lies in a row
$i''\ne i$, let $i'$ be the row different from $i$ and $i''$ and take $Z^0_{i,i'}$. If
$\alpha'=\alpha$, take $Z_i$ if $j\in\{0,1\}$ and $Z^0_{i,i'}$ with $i'\ne i$ if $j=2$. In each case $\delta_\alpha=1$ and $\alpha'$ lies
outside the support whenever $\alpha'\ne\alpha$.
\end{proof}

\begin{lemma}[gate flip]\label{lem:gateflip}
Let $\gamma\in\Gamma$, let $\alpha,\alpha'\in[3]\times[3]$, and let $U\subseteq B_\Sigma$ contain
$z^\gamma_\alpha$ and no gate bit of $\gamma$ other than $z^\gamma_\alpha$ and $z^\gamma_{\alpha'}$.
Then
\[
\Bigl|\sum_{y\in\BSol(\Sigma)}\chi_U(y)\Bigr|\le
\bigl|\{y\in\BSol(\Sigma):\lambda_y(\act(\gamma))=1\}\bigr|.
\]
\end{lemma}

\begin{proof}
Split $\BSol(\Sigma)$ into $\mathcal B_1=\{y:\lambda_y(\act(\gamma))=1\}$ and
$\mathcal B_0=\{y:\lambda_y(\act(\gamma))=0\}$. Since $|\chi_U|=1$, the sum over $\mathcal B_1$ has
absolute value at most $|\mathcal B_1|$. Take $\delta$ as in \cref{lem:kernel}, and let $y'$ agree
with $y$ except that $y'(z^\gamma_{i,j})=y(z^\gamma_{i,j})\oplus\delta_{i,j}$. Then
$\lambda_{y'}=\lambda_y$ and $z^{\gamma'}(y')=z^{\gamma'}(y)$ for $\gamma'\ne\gamma$. For
$y\in\mathcal B_0$ the condition $\GL(z^\gamma(y);0,b')$ holds with $b'=\lambda_y[\vec s_\gamma]$.
Adding $\delta$ keeps all row parities $0$ and the parity of the last column, and the clause
conditions follow from \cref{lem:gate}(i). By \cref{lem:bsol}(i), $y\mapsto y'$ is therefore an
involution of $\mathcal B_0$. Among the variables of $U$ only $z^\gamma_\alpha$ changes, because
$\delta_{\alpha'}=0$ when $\alpha'\ne\alpha$. Hence $\chi_U(y')=-\chi_U(y)$, and the sum over
$\mathcal B_0$ vanishes.
\end{proof}

\begin{definition}[rarely active gates]\label{def:actbound}
For $\beta_0\ge0$ the system $\Sigma$ satisfies $\AB(\beta_0)$ if
$|\{y\in\BSol(\Sigma):\lambda_y(\act(\gamma))=1\}|\le\beta_0|\BSol(\Sigma)|$ for every
$\gamma\in\Gamma$.
\end{definition}

\begin{lemma}[small sets]\label{lem:small}
If $\Sigma$ satisfies $\AB(\beta_0)$, then
$|\sum_{y\in\BSol(\Sigma)}\chi_U(y)|\le\beta_0|\BSol(\Sigma)|$ for every $U\subseteq B_\Sigma$ with
$1\le|U|\le2$.
\end{lemma}

\begin{proof}
Pick $v\in U$. If $v=(s,\nu)$, at most two of the copies of $s$ lie in $U$, so some copy
$(s,\nu_2)$ lies outside $U$, and the sum is $0$ by \cref{lem:shareflip}. If $v=z^\gamma_\alpha$,
let $\alpha'$ be such that the other element of $U$ is $z^\gamma_{\alpha'}$ if it is a gate bit of
$\gamma$, and let $\alpha'=\alpha$ otherwise. Then \cref{lem:gateflip} and $\AB(\beta_0)$ give the
bound.
\end{proof}

\begin{lemma}[cut]\label{lem:cut}
Let $q\ge1$ and $0\le j<j'<3q$. There are $i_0\in[q]$ and $\nu_1,\nu_2\in[3]$ with
$j\le i_0+q\nu_1<j'$ and $i_0+q\nu_2\notin[j,j')$, and in particular $\nu_1\ne\nu_2$.
\end{lemma}

\begin{proof}
If $j\ge q$, write $j=i_0+q\nu_1$ with $i_0=j\bmod q$ and $\nu_1=\lfloor j/q\rfloor\in\{1,2\}$, and
take $\nu_2=0$. Then $i_0+q\nu_1=j\in[j,j')$ and $i_0<q\le j$. If $j<q$ and $j'\le j+2q$, take
$i_0=j$, $\nu_1=0$ and $\nu_2=2$. Then $j\in[j,j')$ and $j+2q\ge j'$. If $j<q$ and $j'>j+2q$, take
$i_0=j'-2q$, $\nu_1=1$ and $\nu_2=2$. Then $i_0<q$ because $j'<3q$, and $i_0>j\ge0$. The position
$i_0+q=j'-q$ satisfies $j<j+q<j'-q<j'$, and the position $i_0+2q=j'$ lies outside $[j,j')$.
\end{proof}

\begin{lemma}[ring structure]\label{lem:ringstructure}
Let $\Sigma$ be well formed and $\rho=(g_0,\dots,g_{q-1};r)\in\Rings_\Sigma$. Then $q\ge1$, every
group is either $\cp(s)$ for a symbol $s$ or a triple of three distinct gate bits of one gate, all
entries of a group have the same owner, which we call the owner of the group, distinct groups of
$\rho$ have distinct owners, and $\Pos_\rho$ is injective.
\end{lemma}

\begin{proof}
The ring of an equation has the groups $\cp(s_1),\dots,\cp(s_q)$ with $q\ge1$ and distinct $s_i$.
The ring $(\Row^\gamma_i,\cp(\act(\gamma));0)$ has the owners $\gamma$ and $\act(\gamma)$. The column
ring of $\gamma$ has the owners $\gamma$, $\act(\gamma)$ and the symbols of $\vec s_\gamma$, which
are distinct since the symbols of a gate are. The triples $\Row^\gamma_i$ and $\Col^\gamma$
consist of distinct gate bits. If $\Pos_\rho(i+q\nu)=\Pos_\rho(i'+q\nu')$, then $g_i(\nu)$ and
$g_{i'}(\nu')$ are equal and have the same owner, so $i=i'$, and $\nu=\nu'$ because the entries of a
group are distinct.
\end{proof}

\begin{lemma}[intervals]\label{lem:interval}
Let $\Sigma$ be well formed and satisfy $\AB(\beta_0)$. For every $\rho\in\Rings_\Sigma$ and
$0\le j<j'<|\rho|$,
\[
\Bigl|\sum_{y\in\BSol(\Sigma)}\ \prod_{i=j}^{j'-1}\sigma\bigl(y(\Pos_\rho(i))\bigr)\Bigr|
\le\beta_0|\BSol(\Sigma)|.
\]
\end{lemma}

\begin{proof}
Let $U=\{\Pos_\rho(i):j\le i<j'\}$. By \cref{lem:ringstructure} the product equals $\chi_U(y)$. Let
$q$ be the number of groups, take $i_0,\nu_1,\nu_2$ from \cref{lem:cut}, and let $\nu_3$ be the
third element of $[3]$. A base variable of $U$ with the owner of $g_{i_0}$ equals
$\Pos_\rho(i)=g_{i'}(\nu')$ for some $i\in[j,j')$. Then $i'=i_0$, because distinct groups have
distinct owners, and $i=i_0+q\nu'\in[j,j')$, so $\nu'\ne\nu_2$.

If $g_{i_0}=\cp(s)$, then $(s,\nu_1)=\Pos_\rho(i_0+q\nu_1)\in U$, and $(s,\nu_2)\notin U$ by the
preceding paragraph, so the sum vanishes by \cref{lem:shareflip}. If $g_{i_0}$ is a triple of gate
bits of $\gamma$, the preceding paragraph shows that the gate bits of $\gamma$ in $U$ lie among
$g_{i_0}(\nu_1)$ and $g_{i_0}(\nu_3)$, and $g_{i_0}(\nu_1)\in U$. \Cref{lem:gateflip} and
$\AB(\beta_0)$ give the bound.
\end{proof}

\begin{proposition}[moments of compiled formulas]\label{prop:moments}
Let $\Sigma$ be well formed and satisfy $\AB(\beta_0)$ for some $\beta_0\ge0$. Then all variables
$v\ne v'$ of $B_\Sigma\sqcup\Ph_\Sigma$ satisfy
\[
\Bigl|\sum_{x\in\Sols(\Sigma)}\sigma(x_v)\Bigr|\le\beta_0|\Sols(\Sigma)|,\qquad
\Bigl|\sum_{x\in\Sols(\Sigma)}\sigma(x_v)\sigma(x_{v'})\Bigr|\le\beta_0|\Sols(\Sigma)|.
\]
\end{proposition}

\begin{proof}
Write $R=|\Rings_\Sigma|$ and use the bijection $\Theta$ of \cref{lem:bsol}(ii), so that
$|\Sols(\Sigma)|=2^R|\BSol(\Sigma)|$.

\emph{Base variables only.} If $v\in B_\Sigma$, then
$\sum_x\sigma(x_v)=2^R\sum_y\chi_{\{v\}}(y)$, and \cref{lem:small} gives the bound
$2^R\beta_0|\BSol(\Sigma)|=\beta_0|\Sols(\Sigma)|$. The same argument with $\chi_{\{v,v'\}}$ applies
when $v$ and $v'$ are distinct base variables.

\emph{A phase variable and a function that does not depend on its ring.} Let $v=\varphi_{\rho,j}$
and let $g$ be the constant function $1$, or $x\mapsto\sigma(x_{v'})$ with $v'\in B_\Sigma$, or
$x\mapsto\sigma(x_{v'})$ with $v'=\varphi_{\rho',j'}$ and $\rho'\ne\rho$. For fixed $y$, flipping
the coordinate $\eta_\rho$ is an involution of $\bits^{\Rings_\Sigma}$. It multiplies
$\sigma(\Theta(y,\eta)_v)=\sigma(\eta_\rho)\sigma(\mathrm{pf}_\rho(y,j))$ by $-1$ and leaves
$g(\Theta(y,\eta))$ unchanged. Hence $\sum_\eta\sigma(\Theta(y,\eta)_v)g(\Theta(y,\eta))=0$ for
every $y$, and the sum over $\Sols(\Sigma)$ is $0$. This covers a single phase variable, a phase
variable with a base variable, and two phase variables of different rings.

\emph{Two phase variables of the same ring.} Let $v=\varphi_{\rho,j}$ and $v'=\varphi_{\rho,j'}$ with
$j<j'<|\rho|$, which suffices because the product is symmetric. Then
$\sigma(\Theta(y,\eta)_v)\sigma(\Theta(y,\eta)_{v'})=\sigma(\mathrm{pf}_\rho(y,j))\sigma(\mathrm{pf}_\rho(y,j'))
=\prod_{i=j}^{j'-1}\sigma(y(\Pos_\rho(i)))$, which does not depend on $\eta$. So the sum over
$\Sols(\Sigma)$ equals $2^R$ times the sum in \cref{lem:interval}, which gives the bound.
\end{proof}

\begin{lemma}[from all variables to models]\label{lem:bridge}
Let $F$ be a CNF formula, let $V'\supseteq\vars(F)$ be finite and let $\beta_0\ge0$. Suppose that
$|\sum_{x\in\Sols_{V'}(F)}\sigma(x_i)|\le\beta_0|\Sols_{V'}(F)|$ for every $i\in V'$ and
$|\sum_{x\in\Sols_{V'}(F)}\sigma(x_i)\sigma(x_j)|\le\beta_0|\Sols_{V'}(F)|$ for all distinct
$i,j\in V'$. Then $\beta(F)\le\beta_0$.
\end{lemma}

\begin{proof}
Restriction to $\vars(F)$ maps $\Sols_{V'}(F)$ onto $\Models(F)$ with fibres of size
$2^{|V'\setminus\vars(F)|}$. Hence for $i,j\in\vars(F)$ the sums over $\Sols_{V'}(F)$ are
$2^{|V'\setminus\vars(F)|}$ times the sums over $\Models(F)$, and so is the number of elements. If
$F$ is satisfiable, dividing gives $|\beta_i(F)|\le\beta_0$ and $|\beta_{ij}(F)|\le\beta_0$ for $i\ne j$. If $F$
is unsatisfiable, all biases are $0\le\beta_0$.
\end{proof}

\subsection{Exactness, size and exceptional clauses}

\begin{lemma}[exactness and size]\label{lem:size}
Let $\Sigma=(E,\Gamma)$ be a parity-gate system all of whose rings have at least one group, and let
$\Lambda$ be the sum of the lengths of the equations of $\Sigma$ plus
$\sum_{\gamma\in\Gamma}(8+|\vec s_\gamma|)$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The formula $\Comp(\Sigma)$ is an exact 3-CNF.
\item There are $|\Ph_\Sigma|=3\Lambda$ phase variables, and $|\Comp(\Sigma)|\le12\Lambda+6|\Gamma|$.
\item The formula $\Comp(\Sigma)$ has at least $9|\Gamma|$ variables, and every exact 3-CNF $F$ has
$|\vars(F)|\le3|F|$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), the three variables $\varphi_{\rho,j}$, $\Pos_\rho(j)$ and $\varphi_{\rho,j^+}$ of a ring
clause are distinct. The middle one is a base variable, and $j\ne j^+$ because $|\rho|\ge3$. So
\cref{lem:xor}(ii) applies, and the gate clauses have three distinct gate bits. For (ii), the ring
of an equation has as many groups as the equation has symbols, the three row rings of a gate have
two groups each, and the column ring has $2+|\vec s_\gamma|$ groups. So there are $\Lambda$ groups
in total and $|\Ph_\Sigma|=\sum_\rho3q_\rho=3\Lambda$. Every phase variable contributes at most four
ring clauses and every gate six gate clauses, so $|\Comp(\Sigma)|\le4\cdot3\Lambda+6|\Gamma|$. For
(iii), every gate bit $z^\gamma_{i,j}$ occurs in the gate clause
$z^\gamma_{i,0}\vee\neg z^\gamma_{i,1}\vee z^\gamma_{i,2}$, and every clause of an exact 3-CNF
contributes three variables.
\end{proof}

\begin{lemma}[exceptional clauses of compiled formulas]\label{lem:excompile}
Let $\Sigma$ be well formed and let $x$ be an assignment of $B_\Sigma\sqcup\Ph_\Sigma$ that
satisfies $\Comp(\Sigma)$, with $y=x|_{B_\Sigma}$. Then
\[
\exc_{\Comp(\Sigma)}(x)=6\cdot\bigl|\{\gamma\in\Gamma:\lambda_y(\act(\gamma))=1\}\bigr|.
\]
\end{lemma}

\begin{proof}
Ring clauses contain a phase variable and gate clauses do not, so the two sets of clauses are
disjoint. The six gate clauses of a gate are pairwise distinct and distinct from those of other
gates. By \cref{lem:xor}(i) and~(iii) and the distinctness shown in \cref{lem:size}(i), no ring
clause is exceptional. By \cref{lem:bsol}, $y\in\BSol(\Sigma)$ and $\GL(z^\gamma(y);b,b')$ holds with
$b=\lambda_y(\act(\gamma))$. For a row $(z_0,z_1,z_2)$ the two gate clauses have
$\ind{z_0=1}+\ind{z_1=0}+\ind{z_2=1}$ and $\ind{z_0=0}+\ind{z_1=1}+\ind{z_2=1}$ satisfied literals.
If $b=1$, the row is $(0,0,1)$ or $(1,1,1)$ by \cref{lem:gate}(ii), and both counts equal $2$. If
$b=0$, the row is $(0,0,0)$, $(0,1,1)$, $(1,0,1)$ or $(1,1,0)$, and the pairs of counts are
$(1,1)$, $(1,3)$, $(3,1)$ and $(1,1)$. Hence an active gate contributes exactly six exceptional
clauses and an inactive gate none.
\end{proof}

\section{The double-address system}\label{sec:da}

Throughout this section $P=(n,w;(\kappa_j,W_j)_{j\in[m]})$ is a constraint system, $e\in\NN$,
$Q=2^e$ and $L=2^w$. We prove the two propositions on the formula $\Phi_{P,e}$ from which the main
reductions follow.

\begin{proposition}[the compiler]\label{prop:compiler}
Let $P$ be a constraint system with width $w$ and $m$ constraints, and let $e\in\NN$ with $2w\le
e$. Then $\Phi_{P,e}$ is an exact 3-CNF, it is satisfiable if and only if $P$ is satisfiable, and
$\beta(\Phi_{P,e})\cdot2^e\le1$. If $m=0$, then $\beta(\Phi_{P,e})=0$. Moreover
$|\Phi_{P,e}|\le1024(m+1)2^e$, and if $m\ge1$, then $|\Phi_{P,e}|\ge2^e$.
\end{proposition}

\begin{proposition}[exceptional clauses of the double-address formula]\label{prop:daexc}
For every $e\in\NN$, every assignment of the base and phase variables of $\DA(P,e)$ that satisfies
$\Phi_{P,e}$ has exactly $18m$ exceptional clauses.
\end{proposition}

The two bounds of \cref{prop:compiler} combine into a single bound in terms of the size of the
formula.

\begin{corollary}[bias against size]\label{cor:compiler}
Let $P$ be a constraint system with width $w$ and $m$ constraints, and let $e\in\NN$ with $2w\le
e$. Then $|\Phi_{P,e}|\ge1$ and
\[
\beta(\Phi_{P,e})\le\frac{1024(m+1)}{|\Phi_{P,e}|}.
\]
\end{corollary}

\begin{proof}
The equation $(\sy{one};1)$ of $\DA(P,e)$ gives a ring with one group, whose phase variables
contribute ring clauses to $\Phi_{P,e}$, so $M=|\Phi_{P,e}|\ge1$. By \cref{prop:compiler},
$\beta(\Phi_{P,e})\le2^{-e}$ and $M\le1024(m+1)2^e$, hence $2^{-e}\le1024(m+1)/M$.
\end{proof}

\subsection{Logical solutions}

\begin{lemma}[well formed systems]\label{lem:daok}
For every instance $I$ of binary Vector-Sum and every $k\in\NN$, the systems $\DA(P,e)$ and
$\Vsys(I,k)$ are well formed.
\end{lemma}

\begin{proof}
Every equation is non-empty. In (E2) the symbols $\sy{pre}_{j,b,p}$, $\sy{pre}_{j,b,p-1}$ and
$\sy{sel}_{j,b,p}$ are distinct. In (E4) the symbols $\sy{sel}_{j,b,p}$ are indexed by distinct
$p$, and in (E5) the symbols $\sy{bkt}_{j,b,u}$ are indexed by distinct pairs $(b,u)$. In (E6) the
map $u'\mapsto u\oplus u'$ is injective. The gates of (G1) and (G2) have distinct symbols. The
equations and gates of $\Vsys(I,k)$ are checked in the same way, and in the equation of a row $i$
the symbols $\sy{sel}_{\iota,p+1}$ are indexed by distinct pairs $(\iota,p)$.
\end{proof}

\begin{lemma}[unary chains]\label{lem:onehot}
Let $Q'\ge1$ and let $\xi,\zeta\in\bits^{[Q']}$ satisfy $\zeta_0=\xi_0$, $\zeta_{p+1}=\zeta_p\oplus
\xi_{p+1}$ and the implication $\xi_{p+1}=1\Rightarrow\zeta_p=0$ for $p+1<Q'$, and $\zeta_{Q'-1}=1$.
Then a unique $p_0\in[Q']$ has $\xi_p=\ind{p=p_0}$ and $\zeta_p=\ind{p_0\le p}$ for all $p\in[Q']$.
\end{lemma}

\begin{proof}
By induction $\zeta_p=\xi_0\oplus\dots\oplus\xi_p$. Since $\zeta_{Q'-1}=1$, some $\xi_p$ equals
$1$, and we let $p_0$ be the least such $p$. Then $\xi_p=\zeta_p=0$ for $p<p_0$, and $\zeta_{p_0}=1$.
If $\zeta_p=1$ for some $p\ge p_0$ with $p+1<Q'$, then $\xi_{p+1}=1$ would force $\zeta_p=0$, so
$\xi_{p+1}=0$ and $\zeta_{p+1}=\zeta_p=1$. Induction gives $\xi_p=0$ and $\zeta_p=1$ for
$p_0<p<Q'$. Uniqueness is clear.
\end{proof}

\begin{lemma}[encoding and decoding]\label{lem:decode}
The map $\enc:\Val(P,e)\to\bits^{\Sym}$ is injective, and its image is $\LSol(\DA(P,e))$.
\end{lemma}

\begin{proof}
For injectivity, $x(v)=\enc(x,A)(\sy{src}_v)$, and $A_j^b$ is the unique $p$ with
$\enc(x,A)(\sy{sel}_{j,b,p})=1$.

Next let $(x,A)$ be valid and $\lambda=\enc(x,A)$. We show $\lambda\in\LSol(\DA(P,e))$. Equation (E1)
holds. For (E2) write $A=A_j^b$. For $p\ge1$ we have $\ind{A\le p}\oplus\ind{A\le p-1}=\ind{A=p}$,
and for $p=0$ we have $\ind{A\le0}=\ind{A=0}$. Equation (E3) holds because $A\le Q-1$. For (E4),
$\bigoplus_{\lab(p)=u}\ind{p=A}=\ind{\lab(A)=u}$. For (E5), the sum over the $u$ with $\dig_t(u)=1$
of $\ind{\lab(A_j^b)=u}$ is $\dig_t(\lab(A_j^b))$, so the equation reads
$x(\kappa_j(t))=\dig_t(\lab(A_j^0))\oplus\dig_t(\lab(A_j^1))=\dig_t(\wrd(A_j^0,A_j^1))$, which is
part of validity. For (E6),
$\bigoplus_{u'\in W_j\cap[L]}\ind{\lab(A_j^1)=u\oplus u'}=\ind{u\oplus\lab(A_j^1)\in W_j}$, because
$u'\mapsto u\oplus u'$ is a bijection of $[L]$ and $u\oplus\lab(A_j^1)<L$. A gate
$(\sy{sel}_{j,b,p};\sy{pre}_{j,b,p-1})$ is active only for $p=A_j^b$, and then
$\lambda(\sy{pre}_{j,b,p-1})=\ind{A_j^b\le p-1}=0$. A gate
$(\sy{sel}_{j,0,p};\sy{look}_{j,\lab(p)},\sy{one})$ is active only for $p=A_j^0$, and then
$\lambda(\sy{look}_{j,\lab(p)})=\ind{\wrd(A_j^0,A_j^1)\in W_j}=1$, so its right-hand side has parity
$1\oplus1=0$.

Finally let $\lambda\in\LSol(\DA(P,e))$. Equation (E1) gives $\lambda(\sy{one})=1$. For fixed $j$ and $b$
put $\xi_p=\lambda(\sy{sel}_{j,b,p})$ and $\zeta_p=\lambda(\sy{pre}_{j,b,p})$. The equations (E2) and
(E3) and the gates (G1) give exactly the hypotheses of \cref{lem:onehot}, which yields $A_j^b\in[Q]$
with $\lambda(\sy{sel}_{j,b,p})=\ind{p=A_j^b}$ and $\lambda(\sy{pre}_{j,b,p})=\ind{A_j^b\le p}$. Then
(E4) gives $\lambda(\sy{bkt}_{j,b,u})=\ind{\lab(A_j^b)=u}$, and (E6), computed as above, gives
$\lambda(\sy{look}_{j,u})=\ind{u\oplus\lab(A_j^1)\in W_j}$. The gate of (G2) with $p=A_j^0$ is active,
so $\lambda(\sy{look}_{j,\lab(A_j^0)})=1$, that is, $\wrd(A_j^0,A_j^1)\in W_j$. Put
$x(v)=\lambda(\sy{src}_v)$. Equation (E5) then gives $x(\kappa_j(t))=\dig_t(\wrd(A_j^0,A_j^1))$. So
$(x,A)$ is valid, and the formulas just obtained show that $\lambda=\enc(x,A)$ on every symbol.
\end{proof}

\subsection{Counting addresses}

\begin{lemma}[labels]\label{lem:label}
Let $w\le e$. Every $u\in[L]$ has exactly $2^{e-w}$ preimages under $\lab:[Q]\to[L]$, namely the
numbers $u+Li$ with $i\in[2^{e-w}]$. For $u\in[L]$ and $W'\subseteq[L]$ the number of $u'\in[L]$ with
$u\oplus u'\in W'$ is $|W'|$. Moreover $\wrd(p,p')=\wrd(p',p)$.
\end{lemma}

\begin{proof}
We have $Q=L\cdot2^{e-w}$, and every $p\in[Q]$ is uniquely $p=u+Li$ with $u=p\bmod L$ and
$i\in[2^{e-w}]$. The map $u'\mapsto u\oplus u'$ is an involution of $[L]$. The last statement is the
commutativity of $\oplus$.
\end{proof}

\begin{lemma}[address counting]\label{lem:addr}
Let $w\le e$. For all $j_0\in[m]$, $b\in\bits$ and $p_0\in[Q]$,
\[
Q\cdot\bigl|\{(x,A)\in\Val(P,e):A_{j_0}^b=p_0\}\bigr|=|\Val(P,e)|.
\]
\end{lemma}

\begin{proof}
Fix $x$. Let $W_j(x)$ be the set of $u\in W_j\cap[L]$ with $\dig_t(u)=x(\kappa_j(t))$ for all
$t\in[w]$, and let $\Pi_j(x)=\{(p,p')\in[Q]^2:\wrd(p,p')\in W_j(x)\}$. Since $\wrd(p,p')<L$, the pair
$(x,A)$ is valid if and only if $(A_j^0,A_j^1)\in\Pi_j(x)$ for every $j$. For $p\in[Q]$,
\cref{lem:label} gives
\[
\bigl|\{p':(p,p')\in\Pi_j(x)\}\bigr|=2^{e-w}\bigl|\{u'\in[L]:\lab(p)\oplus u'\in W_j(x)\}\bigr|
=2^{e-w}|W_j(x)|,
\]
a number $\phi_j(x)$ that does not depend on $p$. By the symmetry of $\wrd$ the same number counts
the $p'$ with $(p',p)\in\Pi_j(x)$, and summing over $p$ gives $|\Pi_j(x)|=Q\phi_j(x)$. Hence
\[
\bigl|\{A:(x,A)\in\Val(P,e),\ A_{j_0}^b=p_0\}\bigr|=\phi_{j_0}(x)\prod_{j\ne j_0}|\Pi_j(x)|
=\frac1Q\prod_j|\Pi_j(x)|=\frac1Q\bigl|\{A:(x,A)\in\Val(P,e)\}\bigr|.
\]
Summing over $x$ proves the lemma.
\end{proof}

\begin{lemma}[active gates]\label{lem:active}
For every $(x,A)\in\Val(P,e)$ exactly $3m$ gates of $\DA(P,e)$ are active under $\enc(x,A)$, namely
for each $j$ and $b$ the gate of (G1) with $p=A_j^b$, and for each $j$ the gate of (G2) with
$p=A_j^0$. Consequently every $\lambda\in\LSol(\DA(P,e))$ satisfies
\[
4^{|\Sym|}\prod_\gamma\cnt\bigl(\lambda(\act(\gamma)),\lambda[\vec s_\gamma]\bigr)=\Omega_{P,e},
\qquad\text{where }\Omega_{P,e}=4^{|\Sym|}\bigl(8\cdot32^{Q-1}\bigr)^{3m}.
\]
\end{lemma}

\begin{proof}
The activator of a gate of (G1) is $\sy{sel}_{j,b,p}$, that of a gate of (G2) is
$\sy{sel}_{j,0,p}$, and $\enc(x,A)(\sy{sel}_{j,b,p})=\ind{p=A_j^b}$. This gives the first statement.
There are $3Qm$ gates. By \cref{lem:decode}, $\lambda=\enc(x,A)$ for a valid $(x,A)$, and $\lambda$
satisfies all gates, so every active gate contributes $\cnt(1,0)=8$ and every inactive gate
$\cnt(0,\cdot)=32$ by \cref{lem:gate}(iii). The product is $8^{3m}32^{3m(Q-1)}$.
\end{proof}

\begin{lemma}[activation]\label{lem:ab}
If $w\le e$, then $Q\cdot|\{y\in\BSol(\DA(P,e)):\lambda_y(\act(\gamma))=1\}|=|\BSol(\DA(P,e))|$ for
every gate $\gamma$. In particular $\DA(P,e)$ satisfies $\AB(2^{-e})$.
\end{lemma}

\begin{proof}
The activator is $\sy{sel}_{j,b,p}$ for some $j$, $b$ and $p$. By \cref{lem:active} the hypothesis
of \cref{lem:fibre}(ii) holds with $\Omega=\Omega_{P,e}$. By \cref{lem:fibre}(ii) and
\cref{lem:decode},
\[
\begin{aligned}
\bigl|\{y\in\BSol(\DA(P,e)):\lambda_y(\sy{sel}_{j,b,p})=1\}\bigr|
&=\Omega\,\bigl|\{\lambda\in\LSol(\DA(P,e)):\lambda(\sy{sel}_{j,b,p})=1\}\bigr|\\
&=\Omega\,\bigl|\{(x,A)\in\Val(P,e):A_j^b=p\}\bigr|,
\end{aligned}
\]
and with $\mathcal P=\bits^{\Sym}$ also $|\BSol(\DA(P,e))|=\Omega|\LSol(\DA(P,e))|=\Omega|\Val(P,e)|$.
\Cref{lem:addr} concludes.
\end{proof}

\subsection{Satisfiability and size}

\begin{lemma}[satisfiability]\label{lem:dasat}
If $w\le e$, then $\Phi_{P,e}$ is satisfiable if and only if $P$ is satisfiable.
\end{lemma}

\begin{proof}
By \cref{lem:bsol}(ii), \cref{lem:fibre}(i) and \cref{lem:decode}, $\Phi_{P,e}$ is satisfiable if
and only if $\Val(P,e)\ne\emptyset$. If $(x,A)$ is valid, then $u_j=\wrd(A_j^0,A_j^1)$ lies in $W_j$,
satisfies $u_j<L$ and has the bits of $x$ on the scope, so $x$ satisfies $P$. Conversely, if $x$
satisfies $P$, choose for every $j$ a witness $u_j\in W_j$ with $u_j<L$. Since $L\le Q$, the pair
$A_j=(0,u_j)$ lies in $[Q]^2$ and $\wrd(0,u_j)=u_j$, so $(x,A)$ is valid.
\end{proof}

\begin{lemma}[size]\label{lem:dasize}
If $2w\le e$, then $|\Phi_{P,e}|\le1024(m+1)2^e$. If $m\ge1$, then $|\Phi_{P,e}|\ge2^e$.
\end{lemma}

\begin{proof}
There are $3Qm$ gates, each with $8+|\vec s_\gamma|\le10$. The equation (E1) has length $1$. For
each $j$ and $b$ there are $Q$ equations (E2) of length at most $3$, one equation (E3) of length
$2$, and $L$ equations (E4) of length exactly $1+2^{e-w}$ by \cref{lem:label}. For each $j$ there
are $w$ equations (E5) of length at most $1+2L$ and $L$ equations (E6) of length at most $1+L$.
Since $L\cdot2^{e-w}=Q$, the total length for one $j$ is at most
\[
2\bigl(3Q+2+L+Q\bigr)+w(1+2L)+L(1+L)=8Q+4+3L+w+2wL+L^2\le19Q,
\]
because $w<2^w=L$, $L\le L^2\le Q$ by $2w\le e$, $wL\le L^2\le Q$ and $1\le Q$. With $\Lambda$ as in
\cref{lem:size} we get $\Lambda\le1+19Qm+30Qm$, so
$|\Phi_{P,e}|\le12(1+49Qm)+18Qm=12+606Qm\le1024(m+1)Q$. For the lower bound, \cref{lem:size}(iii)
gives $27Qm\le|\vars(\Phi_{P,e})|\le3|\Phi_{P,e}|$, hence $|\Phi_{P,e}|\ge9Qm\ge Q$ when $m\ge1$.
\end{proof}

\begin{proof}[Proof of \cref{prop:compiler}]
Exactness follows from \cref{lem:daok} and \cref{lem:size}(i), and satisfiability from
\cref{lem:dasat}. By \cref{lem:ab}, \cref{prop:moments} applies with $\beta_0=2^{-e}$, and
\cref{lem:bridge} with $V'=B_\Sigma\sqcup\Ph_\Sigma$ for $\Sigma=\DA(P,e)$ gives
$\beta(\Phi_{P,e})\le2^{-e}$. If $m=0$, there are no gates, $\AB(0)$ holds vacuously, and the same
argument gives $\beta(\Phi_{P,e})=0$. The size bounds are \cref{lem:dasize}.
\end{proof}

\begin{proof}[Proof of \cref{prop:daexc}]
Let $x$ be an assignment of the base and phase variables of $\DA(P,e)$ that satisfies
$\Phi_{P,e}$, and let $y$ be its restriction to the base variables. By
\cref{lem:bsol}, $y\in\BSol(\DA(P,e))$, and by \cref{lem:fibre}(i) and \cref{lem:decode},
$\lambda_y=\enc(x',A)$ for a valid pair $(x',A)$. By \cref{lem:active} exactly $3m$ gates are
active, and \cref{lem:excompile} gives $6\cdot3m$ exceptional clauses. \Cref{lem:decode} uses no
relation between $w$ and $e$.
\end{proof}

The hypothesis $2w\le e$ of \cref{prop:compiler} is used only for the size bound. The bias bound
needs $w\le e$ only, through \cref{lem:addr}.

\section{The reductions}\label{sec:reductions}

\subsection{Front ends}

\begin{lemma}[3-CNF front end]\label{lem:satfront}
For every 3-CNF instance $H$ with $m$ clauses, the system $P_H$ has width $3$ and $m$ constraints,
and $P_H$ is satisfiable if and only if $H$ is.
\end{lemma}

\begin{proof}
If $x$ satisfies the constraint $i$ through $u\in W_i$ with $u<8$, then some $t$ has
$\theta_{i,t}=\dig_t(u)=x(v_{i,t})$. Conversely, if $x(v_{i,t})=\theta_{i,t}$, then the number
$u=x(v_{i,0})+2x(v_{i,1})+4x(v_{i,2})<8$ has $\dig_t(u)=x(v_{i,t})$ for all $t$ and lies in $W_i$.
\end{proof}

\begin{lemma}[clique front end]\label{lem:cliquefront}
For every simple graph $G$ on $[N]$ and every $k\in\NN$, the system $P_{G,k}$ has width $2l$ and
$k^2$ constraints, and $P_{G,k}$ is satisfiable if and only if $G$ has a $k$-clique.
\end{lemma}

\begin{proof}
For $p<2^l$ the number $p+2^lp'$ has $\dig_t(p+2^lp')=\dig_t(p)$ for $t<l$ and
$\dig_t(p+2^lp')=\dig_{t-l}(p')$ for $t\ge l$, and two numbers below $2^l$ with the same low $l$
bits are equal. Suppose that $x$ satisfies $P_{G,k}$. For $s\in[k]$ the constraint $(s,s)$ has a
witness $u+2^lu$ with $u\in[N]$ whose low bits are $x(s,0),\dots,x(s,l-1)$. Let $\mathrm{vx}(s)$ be
this $u$, which $x$ determines because $u<N<2^l$. For $s\ne s'$ the witness $p+2^lp'$ of the
constraint $(s,s')$ has $p$ and $p'$ adjacent, its low bits give $p=\mathrm{vx}(s)$, and its high
bits give $p'=\mathrm{vx}(s')$. So $\mathrm{vx}(s)$ and $\mathrm{vx}(s')$ are adjacent for $s\ne
s'$. As $G$ has no loops, $\mathrm{vx}$ is injective and its image is a $k$-clique. Conversely, if
the vertices $u_0<\dots<u_{k-1}$ form a $k$-clique, put $x(s,t)=\dig_t(u_s)$. The word
$u_s+2^lu_{s'}<2^{2l}$ has the bits prescribed by the scope of $(s,s')$, and it lies in $W_{s,s}$ if
$s=s'$ and in $W_{s,s'}$ if $s\ne s'$.
\end{proof}

\begin{lemma}[three inequalities]\label{lem:ineq}
The following hold.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item Let $\varepsilon>0$ and $a\in\NN$ with $\varepsilon a\ge1$, and let $Y\ge1$, $Q$ and $M$ be
reals with $Y^a\le Q$ and $1\le M\le YQ$. Then $1/Q\le M^{-1+\varepsilon}$.
\item Let $\Delta>0$ be real and $a,m,e,M\in\NN$ with $\Delta a\ge2048$, $m\ge1$, $am\le e$ and
$2^e\le M\le1024(m+1)2^e$. Then $2^{-e}\le\Delta\log_2(M+2)/M$.
\item Let $f:\NN\to\NN$ be non-decreasing and $m,e,M,M^\ast\in\NN$ with $f(M^\ast)\ge1024(m+1)$
and $M^\ast<2^e\le M\le1024(m+1)2^e$. Then $2^{-e}\le f(M)/M$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), the hypothesis $\varepsilon a\ge1$ forces $a\ge1$, and $Q\ge Y^a\ge1$. If
$\varepsilon\ge1$, then $M^{-1+\varepsilon}\ge1\ge1/Q$. If $\varepsilon<1$, then
$Y=(Y^a)^{1/a}\le Q^{1/a}\le Q^\varepsilon$, using $Q\ge1$ and $1/a\le\varepsilon$, and therefore
$M^{1-\varepsilon}\le(YQ)^{1-\varepsilon}\le YQ^{1-\varepsilon}\le Q^\varepsilon Q^{1-\varepsilon}=Q$.
Taking reciprocals gives the claim. For (ii), $M\ge1$ and $M+2\ge2^e$, so $\log_2(M+2)\ge e$. Then
$M\le1024(m+1)2^e\le2048m\,2^e\le\Delta am\,2^e\le\Delta e\,2^e\le\Delta\log_2(M+2)\,2^e$, and we divide by
$M2^e$. For (iii), $M\ge2^e>M^\ast$, so $f(M)\ge f(M^\ast)\ge1024(m+1)$ and $M\le1024(m+1)2^e\le
f(M)2^e$.
\end{proof}

\subsection{Proofs of the hardness theorems for biases}

\begin{proof}[Proof of \cref{thm:sat}]
Let $a=\lceil1/\varepsilon\rceil+1$, so that $\varepsilon a\ge\varepsilon(1/\varepsilon+1)\ge1$. Let
$H$ have $m$ clauses, let $e=e^{\mathrm{sat}}_a(m)$, $F=\Phi^{\mathrm{sat}}_a(H)$, $M=|F|$ and
$Y=1024(m+1)$. By \cref{lem:satfront}, $P_H$ has width $3$ and $m$ constraints, and $2\cdot3\le e$.
\Cref{prop:compiler} gives (i), and together with \cref{lem:satfront} it gives (ii). For (iii)
suppose first that $m=0$. Then $\beta(F)=0\le M^{-1+\varepsilon}$, where $M\ge1$ by
\cref{cor:compiler}. If $m\ge1$, put $Q=2^e$. By inequality \eqref{eq:log},
$Y^a\le2^{a(\ilog Y+1)}\le2^e=Q$, and \cref{prop:compiler} gives $1\le Q\le M\le YQ$ and
$\beta(F)\le1/Q$, so \cref{lem:ineq}(i) gives $\beta(F)\le M^{-1+\varepsilon}$. For (iv),
since $Y\ge1$, the definition of $\ilog Y$ gives $2^{\ilog Y}\le Y$, so $2^{\ilog Y+1}\le2Y=2^{11}(m+1)$
and
$Q=2^6(2^{\ilog Y+1})^a\le2^{6+11a}(m+1)^a$ and $M\le2^{10}(m+1)Q\le2^{16+11a}(m+1)^{a+1}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:clique}]
Let $a=\lceil2048/\Delta\rceil$, so that $\Delta a\ge2048$. Let $l=\ilog N+1$, $e=4l+ak^2$,
$F=\Phi^{\mathrm{cl}}_a(G,k)$ and $M=|F|$. By \cref{lem:cliquefront}, $P_{G,k}$ has width $2l$, so
that twice the width is at most $e$, and $k^2$ constraints. \Cref{prop:compiler} and
\cref{lem:cliquefront} give (i) and (ii). For (iii) suppose first that $k=0$. Then $\beta(F)=0$, and
the right-hand side is non-negative. If $k\ge1$, \cref{prop:compiler} gives $\beta(F)\le2^{-e}$ and
$2^e\le M\le1024(k^2+1)2^e$, and \cref{lem:ineq}(ii) with $m=k^2$ concludes, since $ak^2\le e$. For
(iv), inequality \eqref{eq:log} gives $2^{4l}=(2^{\ilog N+1})^4\le(2(N+1))^4=16(N+1)^4$, so
$M\le1024(k^2+1)\cdot16(N+1)^4\cdot2^{ak^2}=2^{14+ak^2}(k^2+1)(N+1)^4$.
\end{proof}

\begin{proof}[Proof of \cref{thm:slow}]
Since $f$ is unbounded, $M^\ast_k=f^-(1024(k^2+1))$ exists and $f(M^\ast_k)\ge1024(k^2+1)$. Put
$h(k)=2^{14}(k^2+1)2^{\ilog{M^\ast_k}+1}$. Let $l=\ilog N+1$, $e=4l+\ilog{M^\ast_k}+1$, $F=\Phi^f(G,k)$ and
$M=|F|$. Twice the width of $P_{G,k}$ is $4l\le e$, and (i) and (ii) follow as before. For (iii)
suppose first that $k=0$. Then $\beta(F)=0\le f(M)/M$. If $k\ge1$, then
$M^\ast_k<2^{\ilog{M^\ast_k}+1}\le2^e\le M\le1024(k^2+1)2^e$ and $\beta(F)\le2^{-e}$ by
\cref{prop:compiler}, and \cref{lem:ineq}(iii) with $m=k^2$ and $M^\ast=M^\ast_k$ concludes. For (iv),
$M\le1024(k^2+1)\cdot16(N+1)^4\cdot2^{\ilog{M^\ast_k}+1}=h(k)(N+1)^4$.
\end{proof}

\begin{proof}[Proof of \cref{cor:budget}]
The system $P_{G,k}$ has width $w=2l$ and $m=k^2$ constraints by \cref{lem:cliquefront}, and
$e=4l=2w$. \Cref{prop:compiler} and \cref{lem:cliquefront} give (i). By \cref{prop:compiler} and
inequality \eqref{eq:log}, $M\le1024(k^2+1)2^{4l}\le1024(k^2+1)\cdot16(N+1)^4=2^{14}(k^2+1)(N+1)^4$.
\Cref{cor:compiler} gives $M\ge1$ and $\beta(F)\le1024(k^2+1)/M$, hence $M\beta(F)\le1024(k^2+1)$.
\Cref{prop:daexc} gives (iii), since $18m=18k^2$.
\end{proof}

\subsection{The grouped encoding}

The following construction packs the clauses of a 3-CNF into few constraints of large width. It
follows the grouping in the proofs of \cite[Proposition~8, p.~219]{deHaanKanjSzeider2015} and
\cite[Theorem~11, p.~90:7]{LinRenSunWang2022}, with cyclic repetition filling short groups.

\begin{proposition}[grouped encoding]\label{prop:grouped}
Let $H=(n;c_1,\dots,c_m)$ be a 3-CNF instance, let $b\ge1$, and put $g=\lceil m/b\rceil$. Let
$P^{\mathrm{grp}}_b(H)$ be the constraint system on the $n$ variables of $H$ with width $3g$ and $b$
constraints in which constraint $i\in[b]$ has $g$ slots. Slot $r\in[g]$ holds the clause $c_{1+q}$
with $q=(ig+r)\bmod m$, so that short groups are filled by cyclic repetition. The scope of
constraint $i$ sends $3r+t$ to the variable $v_{1+q,t}$ of the $t$-th literal of that clause, and its
allowed words are the $u<2^{3g}$ such that for every slot $r$ some $t\in[3]$ has
$\dig_{3r+t}(u)=\theta_{1+q,t}$. Let $\Phi^{\mathrm{grp}}_b(H)=\Phi_{P^{\mathrm{grp}}_b(H),6g}$. Then
$P^{\mathrm{grp}}_b(H)$ is satisfiable if and only if $H$ is, and the formula
$F=\Phi^{\mathrm{grp}}_b(H)$, with $M=|F|$ clauses, has the following properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The formula $F$ is an exact 3-CNF.
\item The formula $F$ is satisfiable if and only if $H$ is satisfiable.
\item Its bias satisfies $M\beta(F)\le1024(b+1)$.
\item Its size satisfies $M\le1024(b+1)2^{6g}$.
\end{enumerate}
\end{proposition}

\begin{proof}
An assignment $x\in\bits^n$ satisfies constraint $i$ if and only if the word $u<2^{3g}$ with
$\dig_t(u)=x(\kappa_i(t))$ for all $t$ is allowed, that is, if and only if $x$ satisfies the clauses
in all slots of the group. Every slot holds a clause of $H$. Conversely, if $m\ge1$, every
$q\in[m]$ is $ig+r$ with $i=\lfloor q/g\rfloor<b$, since $q<m\le bg$, and $r=q\bmod g$, so every clause
of $H$ occupies some slot. Hence $P^{\mathrm{grp}}_b(H)$ is satisfiable if and only if $H$ is, and
for $m=0$ both are trivially satisfiable. The width is $w=3g$ and $6g=2w$, so \cref{prop:compiler}
gives (i), (ii) and (iv), and \cref{cor:compiler} gives $M\ge1$ and $\beta(F)\le1024(b+1)/M$, which is
(iii).
\end{proof}

The hypothesis $b\ge1$ is needed, since for $b=0$ the system has no constraints and is satisfiable.

\subsection{The vector system}

Let $I=(d;\cc_0,\dots,\cc_{D-1};\tau)$ and $k\in\NN$, and put $\cc'_0=0$ and $\cc'_{p+1}=\cc_p$ for
$p\in[D]$.

\begin{lemma}[logical solutions of the vector system]\label{lem:vec}
The system $\Vsys(I,k)$ has the following properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For every $\lambda\in\LSol(\Vsys(I,k))$ some $A\in[D+1]^k$ has $\lambda(\sy{sel}_{\iota,p})=\ind{p=A_\iota}$
and $\lambda(\sy{pre}_{\iota,p})=\ind{A_\iota\le p}$ for all $\iota$ and $p$, and
$\sum_{\iota\in[k]}\cc'_{A_\iota}=\tau$. Conversely, for every $A\in[D+1]^k$ with
$\sum_\iota\cc'_{A_\iota}=\tau$ the assignment $\lambda_A$ given by $\sy{one}\mapsto1$,
$\sy{sel}_{\iota,p}\mapsto\ind{p=A_\iota}$ and $\sy{pre}_{\iota,p}\mapsto\ind{A_\iota\le p}$ lies in
$\LSol(\Vsys(I,k))$.
\item The set $\LSol(\Vsys(I,k))$ is non-empty if and only if $I\in\Yes(k)$.
\item Under every $\lambda\in\LSol(\Vsys(I,k))$ exactly $k$ gates are active.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), the equation $(\sy{one};1)$ gives $\lambda(\sy{one})=1$. For fixed $\iota$ the chain
equations, the equation $(\sy{pre}_{\iota,D},\sy{one};0)$ and the gates satisfy the hypotheses of
\cref{lem:onehot} with $Q'=D+1$, which gives $A_\iota$. Then
$\bigoplus_\iota\bigoplus_{p:\cc_p(i)=1}\lambda(\sy{sel}_{\iota,p+1})=\bigoplus_\iota\cc'_{A_\iota}(i)$,
so the equation of the row $i$ reads $1\oplus\bigoplus_\iota\cc'_{A_\iota}(i)=\nb{\tau_i}$, that is,
$\bigoplus_\iota\cc'_{A_\iota}(i)=\tau_i$. Conversely, the chain equations and gates hold for $\lambda_A$
exactly as in the proof of \cref{lem:decode}, the equation $(\sy{pre}_{\iota,D},\sy{one};0)$ holds
because $A_\iota\le D$, and the row equations hold by the computation just made.

For (ii), let $\lambda\in\LSol(\Vsys(I,k))$, take $A$ from (i), and let $S$ be the set of $p\in[D]$
for which the number of $\iota$ with $A_\iota=p+1$ is odd. Then
$\tau=\sum_\iota\cc'_{A_\iota}=\sum_{p\in S}\cc_p$ in $\FF^d$, and every $p\in S$ equals
$A_\iota-1$ for some $\iota$, so $|S|\le k$. Conversely, let $S=\{p_0<\dots<p_{|S|-1}\}$ with $|S|\le k$
and $\sum_{p\in S}\cc_p=\tau$. Put $A_\iota=p_\iota+1$ for $\iota<|S|$ and $A_\iota=0$ for
$\iota\ge|S|$. Then $\sum_\iota\cc'_{A_\iota}=\tau$, and $\lambda_A\in\LSol(\Vsys(I,k))$ by (i).

For (iii), the gate with activator $\sy{sel}_{\iota,p}$ is active exactly when $p=A_\iota$, so
exactly one gate is active for each $\iota$.
\end{proof}

\begin{proof}[Proof of \cref{thm:vector}]
Part (i) follows from \cref{lem:daok} and \cref{lem:size}(i). For (ii), by \cref{lem:bsol}(ii) and
\cref{lem:fibre}(i) the formula $\Psi(I,k)$ is satisfiable if and only if
$\LSol(\Vsys(I,k))\ne\emptyset$, and \cref{lem:vec}(ii) concludes. For (iii), if an assignment $x$ of the base and
phase variables satisfies $\Psi(I,k)$ and $y$ is its restriction to the base variables, then $y\in\BSol(\Vsys(I,k))$ and
$\lambda_y\in\LSol(\Vsys(I,k))$ by \cref{lem:bsol} and \cref{lem:fibre}(i), and $x$ has exactly
$6k$ exceptional clauses by \cref{lem:vec}(iii) and \cref{lem:excompile}. For (iv), a satisfying
assignment can exist only if $I\in\Yes(k)$, by (ii). Conversely, if $I\in\Yes(k)$, then (ii) gives a
model of $\Psi(I,k)$, any extension of it to the base and phase variables satisfies $\Psi(I,k)$, and
it has exactly $6k$ exceptional clauses by (iii).

For (v), there are $k(D+1)$ gates, each with $8+|\vec s_\gamma|\le9$. The equations have total
length at most $1+k(3(D+1)+2)+d(1+kD)$, since the equation of a row has length at most $1+kD$. With
\cref{lem:size}(ii),
\[
|\Psi(I,k)|\le12\bigl(1+k(3D+5)+d+dkD+9k(D+1)\bigr)+6k(D+1)=12+150kD+174k+12d+12dkD.
\]
Expanding $(k+1)(D+2)(d+1)=dkD+2dk+dD+2d+kD+2k+D+2$ and comparing coefficients gives
$|\Psi(I,k)|\le256(k+1)(D+2)(d+1)$.
\end{proof}

\section{Running time and complexity consequences}\label{sec:complexity}

This section derives the complexity consequences of the main theorems. Its results rest on the
formalised statements together with \cref{lem:time}, whose proof is an informal analysis of
algorithms and is not part of the formal development.

\begin{definition}[promise problems]\label{def:promise}
Let $\beta_\ast:\NN\to[0,\infty)$. The allowances used below are given by expressions in $M\ge1$,
and their value at $M=0$ is immaterial. In both problems below the NO instances are the
unsatisfiable exact 3-CNFs. In the \emph{uniform} problem $\mathrm{SAT}_{\mathrm{unif}}[\beta_\ast]$ the YES
instances are the satisfiable exact 3-CNFs $F$ with $\beta(F)\le\beta_\ast(|F|)$, and in the
\emph{law} problem $\mathrm{SAT}_{\mathrm{law}}[\beta_\ast]$ they are the exact 3-CNFs $F$ that admit a
law $\mu$ with $\beta(\mu)\le\beta_\ast(|F|)$. In the \emph{budget problems} the input is a pair $(F,C)$
of an exact 3-CNF $F$ with $M$ clauses and a number $C\in\NN$, the parameter is $C$, and the NO
instances are the pairs with $F$ unsatisfiable. The YES instances are the pairs with $F$ satisfiable
and $M\beta(F)\le C$ in the uniform budget problem, and the pairs for which $F$ admits a law $\mu$ with
$M\beta(\mu)\le C$ in the law budget problem. The empty formula, which is satisfiable and has bias
$0$, is a YES instance of each of these problems, with every $C\in\NN$ in the budget problems. An
algorithm \emph{solves} a promise problem if it answers yes on every YES instance and no on every
NO instance. A \emph{polynomial-time many-one reduction} from a promise problem with YES set $Y$
and NO set $N$ to one with YES set $Y'$ and NO set $N'$ is a map $R$ computable in polynomial time
with $R(Y)\subseteq Y'$ and $R(N)\subseteq N'$ \cite{Goldreich2006}, and a promise problem is
NP-hard if every language in NP, read as the promise problem with YES set the language and NO set
its complement, reduces to it in this sense. For languages these are the usual reductions
\cite[Definition~2.7]{AroraBarak2009}. A \emph{parameterised reduction} from a parameterised
promise problem to another maps an instance $(x,k)$ to an instance $(x',k')$, sends YES instances
to YES instances and NO instances to NO instances, satisfies $k'\le g(k)$, and runs in time
$f(k)|x|^{O(1)}$, for computable functions $f$ and $g$ \cite[Definition~13.1,
p.~424]{CyganEtAl2015}.
\end{definition}

By \cref{rem:uniform} every YES instance of a uniform problem is a YES instance of the corresponding
law problem, and the NO instances agree. Hardness of a uniform problem therefore implies hardness of
the law problem, and an algorithm for a law problem solves the uniform problem. The algorithms below
solve the promise problems. They do not decide membership in the sets of YES instances, which
depends on the biases of the input.

\subsection{Construction time}

We use an ordinary encoding. Numbers are written in binary, a 3-CNF instance lists its clauses, a
constraint system lists its scopes and its allowed words, a graph on $[N]$ is given by its adjacency
matrix, an instance of binary Vector-Sum lists its columns, and the output formula lists its clauses
with the occurring variables renumbered densely as $0,1,2,\dots$.

\begin{lemma}[construction time, not formalised]\label{lem:time}
The following running times hold, with absolute constants in the exponents.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For a constraint system $P$ of width $w$ with $m$ constraints, encoded with length $|P|$, and
for $e\ge2w$, the formula $\Phi_{P,e}$ is computable in time $\bigl(|P|+(m+1)2^e\bigr)^{O(1)}$.
\item For $a\in\NN$, the map $H\mapsto\Phi^{\mathrm{sat}}_a(H)$ is computable in time
$\bigl(|H|+2^{6+11a}(m+1)^{a+1}\bigr)^{O(1)}$, where $|H|$ is the length of $H$. For fixed $a$ this
is polynomial in $|H|$, with a degree that depends on $a$.
\item The map $(G,k)\mapsto\Phi^{\mathrm{cl}}_a(G,k)$ is computable in time
$\bigl(2^{ak^2}(k+1)(N+1)\bigr)^{O(1)}$.
\item If $f$ is computable, then $(G,k)\mapsto\Phi^f(G,k)$ is computable in time
$O(t_f(k))+\bigl((M^\ast_k+1)(k+1)(N+1)\bigr)^{O(1)}$, where $t_f(k)$ is the time needed to compute
$f(0),\dots,f(M^\ast_k)$.
\item The map $(I,k)\mapsto\Psi(I,k)$ is computable in time $(|I|+k+1)^{O(1)}$, where $|I|$ is the
length of $I$ and $k$ enters by its numerical value.
\item For a 3-CNF instance $H$ with $m$ clauses, $b\ge1$, $g=\lceil m/b\rceil$ and $e\ge6g$, the system
$P^{\mathrm{grp}}_b(H)$ of \cref{prop:grouped} and the formula $\Phi_{P^{\mathrm{grp}}_b(H),e}$ are
computable in time $\bigl(|H|+b\,2^{3g}+(b+1)2^e\bigr)^{O(1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first compile a listed parity-gate system $\Sigma$ whose equations are non-empty, whose listing
names only symbols that occur in an equation or a gate, and whose symbols have names of bit length
at most $\nu_0$. All systems compiled below have these properties. With $\Lambda$ as in \cref{lem:size}, every equation of length $q$ yields a ring of $3q$
positions and every gate yields four rings and six gate clauses, so the base variables, the phase
variables and the at most $12\Lambda+6|\Gamma|$ clauses are emitted by one pass over the listing. The
names of base variables consist of a symbol name and a copy index or of a gate index and two
indices in $[3]$, and the names of phase variables consist of a ring index and a position, so all
names have bit length $O(\nu_0+\log(\Lambda+2))$. Sorting the clauses, removing repetitions, and
renumbering the occurring variables densely take $O(\Lambda\log(\Lambda+2))$ comparisons of such
names. Hence $\Comp(\Sigma)$ is computable in time $(\Lambda+|\Gamma|+\nu_0+1)^{O(1)}$ from the listing.

For (i) we list $\DA(P,e)$. We first read $P$ and build, for every constraint $j$, a table of length
$L=2^w$ that marks the words of $W_j$ below $L$, ignoring the others. The equations (E1) to (E3) are
written directly, with $O(Q)$ symbols for each $j$ and $b$. For (E4) we pass once over $p\in[Q]$ and
append $\sy{sel}_{j,b,p}$ to the bucket list of $\lab(p)$, again $O(Q)$ work for each $j$ and $b$.
The equations (E5) take $O(wL)$ symbols for each $j$, and the equations (E6) are enumerated with
the table in $O(L^2)$ operations for each $j$. The gates take $O(Q)$ symbols for each $j$. Since
$2w\le e$ gives $wL\le L^2\le Q$, the listing has $O((m+1)Q)$ symbol occurrences, in accordance with
$\Lambda\le1+49Qm$ from the proof of \cref{lem:dasize}, and symbol names have bit length
$O(\log(n+2)+\log((m+1)Q))$. Together with the first paragraph this gives (i), where $\log(n+2)$ is
at most the length of $P$.

For (ii), the system $P_H$ is computed in time linear in the length of $H$, with width $3$ and
$m$ constraints, and $2^e\le2^{6+11a}(m+1)^a$ for $e=e^{\mathrm{sat}}_a(m)$ by \eqref{eq:log}, as in
the proof of \cref{thm:sat}, so $(m+1)2^e\le2^{6+11a}(m+1)^{a+1}$ and (i) applies. For (iii), $l=\ilog N+1$ is computed directly, the system $P_{G,k}$
has $k^2$ constraints with at most $N^2$ allowed words of $2l$ bits each, read off the adjacency
matrix, and $2^e=2^{4l}2^{ak^2}\le16(N+1)^42^{ak^2}$. For (iv), $M^\ast_k$ is found by evaluating
$f$ at $0,1,2,\dots$ until the value is at least $1024(k^2+1)$, which takes time $O(t_f(k))$
together with the comparisons, and then $2^e\le16(N+1)^4\cdot2(M^\ast_k+1)$ by \eqref{eq:log},
while the system is the one of (iii). For (v), the system $\Vsys(I,k)$ has $1+2k(D+1)$ symbols,
equations of total length $O(1+k(D+1)+d(1+kD))$, where the summand $1$ accounts for the equation
$(\sy{one};1)$ and the equation of a row is listed by scanning all columns for each slot, and
$k(D+1)$ gates, and it is compiled as in the first paragraph. For (vi), each of the $b$ constraints
is computed by scanning the $2^{3g}$ words $u$ and testing $g$ clauses. The scopes repeat variable
indices of bit length $O(\log(n+2))$ at $3bg$ positions, so the system has length
$O\bigl(|H|+bg\log(n+2)+b\,2^{3g}(g+1)\bigr)$. Since $bg<m+b$ and $\log(n+2)\le|H|+1$, this length
and the time to compute the system are polynomial in $|H|+b\,2^{3g}$, and (i) applies with
$2w=6g\le e$.
\end{proof}

\subsection{Hardness at large budgets}

\begin{corollary}[{Hardness at polynomial and unbounded budgets}]\label{cor:hard}
The following hold.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For every fixed $\varepsilon>0$ the problems $\mathrm{SAT}_{\mathrm{unif}}[M^{-1+\varepsilon}]$
and $\mathrm{SAT}_{\mathrm{law}}[M^{-1+\varepsilon}]$ are NP-hard under polynomial-time many-one
reductions in the sense of \cref{def:promise}.
\item For every fixed real $\Delta>0$, a polynomial-time algorithm for
$\mathrm{SAT}_{\mathrm{unif}}[\Delta\log_2(M+2)/M]$ or for
$\mathrm{SAT}_{\mathrm{law}}[\Delta\log_2(M+2)/M]$ would give FPT${}={}$W[1].
\item For every computable non-decreasing unbounded $f:\NN\to\NN$, a polynomial-time algorithm for
$\mathrm{SAT}_{\mathrm{unif}}[f(M)/M]$ or for $\mathrm{SAT}_{\mathrm{law}}[f(M)/M]$ would give
FPT${}={}$W[1].
\end{enumerate}
\end{corollary}

\begin{proof}
For (i), the map $H\mapsto\Phi^{\mathrm{sat}}_a(H)$ of \cref{thm:sat} is computable in polynomial time
by \cref{lem:time}(ii). It sends satisfiable instances to YES instances of the uniform problem and
unsatisfiable instances to NO instances, and its outputs have at least one clause. For (ii), the
map $(G,k)\mapsto\Phi^{\mathrm{cl}}_a(G,k)$ of \cref{thm:clique} is computable in time
$(2^{ak^2}(k+1)(N+1))^{O(1)}$ by \cref{lem:time}(iii), and its outputs have at most
$2^{14+ak^2}(k^2+1)(N+1)^4$ clauses. An algorithm with running time $M^{O(1)}$ for either problem would
therefore decide $k$-Clique in time $g(k)N^{O(1)}$ for a computable $g$. Since $k$-Clique is
W[1]-complete \cite{DowneyFellows1995} \cite[Theorem~13.25, p.~444]{CyganEtAl2015}, this gives
FPT${}={}$W[1]. Part (iii) follows in the same way from \cref{thm:slow} and \cref{lem:time}(iv),
since $M^\ast_k$, $t_f(k)$ and $h(k)$ are computable functions of $k$.
\end{proof}

\begin{proof}[Proof of \cref{thm:budget}]
For membership in XP, run $\Alg_{3C}$ with Gaussian elimination as the oracle and answer yes if and
only if the output is non-empty. On a YES instance of the law budget problem, $F$ admits a law with
biases at most $C/M$ if $M\ge1$, and with biases $0$ if $M=0$, so the output is non-empty by
\cref{thm:search}(ii). On a NO instance it is empty by \cref{thm:search}(i). By \cref{rem:time} the
running time is $O(\log(C+2))+(|F|+1)^{O(C+1)}$, where the first term accounts for reading $C$. The same algorithm solves the uniform budget problem.

For W[1]-hardness, map an instance $(G,k)$ of $k$-Clique to $(\Phi^{\mathrm{cl}}_0(G,k),C)$ with
$C=1024(k^2+1)$. By \cref{lem:time}(iii) with $a=0$ the map is computable in time
$((k+1)(N+1))^{O(1)}$, and the new parameter is a computable function of $k$. By \cref{cor:budget},
if $G$ has a $k$-clique, the formula is satisfiable and has $M\beta(F)\le C$, so the pair is a YES
instance of the uniform budget problem and hence of the law budget problem. Otherwise the formula
is unsatisfiable and the pair is a NO instance. This is a parameterised reduction in the sense of
\cref{def:promise} from the W[1]-complete problem $k$-Clique to both budget problems. An
algorithm with running time $g(C)M^{O(1)}$ would therefore decide $k$-Clique in fixed-parameter time,
and FPT${}={}$W[1] would follow.
\end{proof}

\subsection{Lower bounds under the satisfiability hypothesis}\label{sec:sh}

The exponential time hypothesis has been refuted \cite{OpenAI2026,Anthropic2026,MazorPass2026}. We
use instead the satisfiability hypothesis SH of Stearns and Hunt \cite{StearnsHunt1990}, which
states, in the form given by the MIT Hardness Group \cite{MIT2026}, that for every $\varepsilon>0$
satisfiability of CNF formulas of length $L$ has no algorithm with running time
$O(2^{L^{1-\varepsilon}})$. By their size formulation \cite[Lemma~2.1]{MIT2026} with $k=3$, SH is
equivalent to the statement that for every $\varepsilon>0$ no algorithm decides 3-SAT in time
$2^{O((n+m)^{1-\varepsilon})}$ on formulas with $n$ variables and $m$ clauses. There a 3-CNF has
clauses of at most three distinct literals and no repeated clauses, and $n$ counts all variables,
including unused ones. If no clause is empty, repeating a literal in every clause with fewer than
three literals gives a 3-CNF instance in the sense of \cref{def:sat3} with the same $n$, the same
$m$ and the same satisfying assignments. A formula with an empty clause is unsatisfiable and is
recognised directly. The conversion takes polynomial time, and the resulting instance $H$ has
length $|H|\le(n+m+2)^{O(1)}$.

The following transfer is unconditional. Let $H$ be a 3-CNF instance with $n$ variables and $m$
clauses, let $b\ge1$, and put $g=\lceil m/b\rceil$ and $C=1024(b+1)$. By \cref{prop:grouped} the
formula $F=\Phi^{\mathrm{grp}}_b(H)$ is an exact 3-CNF, satisfiable if and only if $H$ is, with
$M\le1024(b+1)2^{6g}$ clauses and $M\beta(F)\le C$. Hence $(F,C)$ is a YES instance of the uniform
budget problem, and therefore of the law budget problem, if $H$ is satisfiable, and a NO instance of
both otherwise. By \cref{lem:time}(vi) with $e=6g$, and since $b\,2^{3g}\le b\,2^{6g}$ and
$(b+1)2^{6g}\le2b\,2^{6g}$, the pair $(F,C)$ is computed in time $\bigl(|H|+b\,2^{6g}\bigr)^{O(1)}$
with an absolute constant in the exponent. Consequently, if an algorithm solves the uniform or the
law budget problem in time $T(C,M)$ on every input $(F,C)$ with $M=|F|$, then for every rule that
computes $b\ge1$ from $H$ within time $\bigl(|H|+b\,2^{6\lceil m/b\rceil}\bigr)^{O(1)}$, 3-SAT is
decided in time
\[
\bigl(|H|+b\,2^{6\lceil m/b\rceil}\bigr)^{O(1)}+T\bigl(1024(b+1),M\bigr),\qquad
M\le1024(b+1)2^{6\lceil m/b\rceil}.
\]
We write $C^0=1$ for all $C\in\NN$.

\begin{corollary}[the exponent of the budget]\label{cor:sh-budget}
Assume SH, and let $a>0$, $0<\varepsilon\le1$ and $A>0$ be constants. No algorithm solves the uniform
budget problem in time $2^{A(C^a+1)}(M+2)^{A(C^{1-\varepsilon}+1)}$ on every input $(F,C)$ with
$M=|F|$. The same holds for the law budget problem.
\end{corollary}

\begin{proof}
An algorithm for the law budget problem solves the uniform one, so it suffices to treat the uniform
problem. Suppose that such an algorithm exists. Let $q=\max\{1,\lceil a\rceil\}$ and $\gamma=1/(2q)$,
so that $0<\gamma\le1/2$ and $a\gamma\le1/2$. Let $H$ be a 3-CNF instance with $n$ variables and $m$
clauses. If $m=0$, then $H$ is satisfiable. Let $m\ge1$, let $b=\lceil m^\gamma\rceil$, the least
integer with $b^{2q}\ge m$, which binary search computes in time polynomial in $\log_2(m+1)$, and
put $g=\lceil m/b\rceil$ and $C=1024(b+1)$. Then $1\le m^\gamma\le b<m^\gamma+1\le2m^\gamma$, and
$b\le m$ since $m^\gamma\le m$. Hence
\[
b+1\le3m^\gamma,\qquad C\le3072\,m^\gamma,\qquad g\le\frac mb+1\le m^{1-\gamma}+1\le2m^{1-\gamma}.
\]
By the transfer, $(F,C)$ is computed in time $\bigl(|H|+b\,2^{6g}\bigr)^{O(1)}$, and
$b\,2^{6g}\le m\,2^{12m^{1-\gamma}}$, so this time is $|H|^{O(1)}2^{O(m^{1-\gamma})}$.

The output has $M\le1024(b+1)2^{6g}$ clauses, and $1024(b+1)2^{6g}\ge2$, so
$M+2\le2048(b+1)2^{6g}$ and
\[
\log_2(M+2)\le11+\log_2(b+1)+6g\le13+\log_2m+12m^{1-\gamma}\le27\,m^{1-\gamma},
\]
using $\log_2(b+1)\le\log_23+\gamma\log_2m$, $\log_2m\le2\sqrt m$ and $\sqrt m\le m^{1-\gamma}$, which
holds as $1-\gamma\ge1/2$, and $1\le m^{1-\gamma}$. Since $C\ge1$, $a\gamma\le1/2$ and
$0\le1-\varepsilon<1$,
\[
C^a\le3072^a\sqrt m,\qquad
\bigl(C^{1-\varepsilon}+1\bigr)\log_2(M+2)\le\bigl(3072\,m^{\gamma(1-\varepsilon)}+1\bigr)\cdot27\,m^{1-\gamma}
\le82971\,m^{1-\gamma\varepsilon},
\]
where $m^{\gamma(1-\varepsilon)}m^{1-\gamma}=m^{1-\gamma\varepsilon}$ and $m^{1-\gamma}\le m^{1-\gamma\varepsilon}$.
As $\gamma\varepsilon\le1/2$, also $\sqrt m\le m^{1-\gamma\varepsilon}$, and the algorithm runs on
$(F,C)$ in time $2^{t}$ with
\[
t=A(C^a+1)+A\bigl(C^{1-\varepsilon}+1\bigr)\log_2(M+2)\le A\bigl(3072^a+82972\bigr)m^{1-\gamma\varepsilon}.
\]
By the transfer its answer decides $H$. Altogether 3-SAT with $n$ variables and $m$ clauses is
decided in time $|H|^{O(1)}2^{O(m^{1-\gamma\varepsilon})}$, where the constants depend on $a$,
$\varepsilon$ and $A$. With the conversion above, $|H|^{O(1)}=2^{O(\log_2(n+m+2))}$ and $m\le n+m$,
so 3-SAT is decided in time $2^{O((n+m)^{1-\gamma\varepsilon})}$ for $n+m\ge1$. This contradicts SH
with $\gamma\varepsilon>0$ in place of $\varepsilon$.
\end{proof}

The summands $1$ in the exponents keep the bound from degenerating at $C=0$. Without them the bound
at $C=0$ would be a constant for $\varepsilon<1$, which no algorithm meets on large inputs, since it
must read them. The
bound increases with $A$, so the content of \cref{cor:sh-budget} lies in large $A$.

\begin{corollary}[the exponent at logarithmic budget]\label{cor:sh-log}
Assume SH, and fix a real $\Delta>0$, a real $\delta$ with $0<\delta<2$ and a constant $A>0$. No
algorithm solves $\mathrm{SAT}_{\mathrm{unif}}[\Delta\log_2(M+2)/M]$ in time
$2^{A(\log_2(M+2))^{2-\delta}}$ on every input with $M$ clauses. The same holds for
$\mathrm{SAT}_{\mathrm{law}}[\Delta\log_2(M+2)/M]$.
\end{corollary}

\begin{proof}
An algorithm for the law problem solves the uniform one. Suppose that such an algorithm exists, and
let $H$ be a 3-CNF instance with $n$ variables and $m$ clauses. If $m=0$, then $H$ is satisfiable.
Let $m\ge1$, put $b=\lceil\sqrt m\rceil$ and $g=\lceil m/b\rceil$, and let $e=1024(b+1)D$ with the
fixed integer $D=\lceil1/\Delta\rceil$. Then $1\le\sqrt m\le b<\sqrt m+1$, $b\le m$, and
$g\le m/b+1\le\sqrt m+1\le b+1$, so $2\cdot3g\le6(b+1)\le e$. The constraint system
$P=P^{\mathrm{grp}}_b(H)$ of \cref{prop:grouped} has width $3g$ and $b\ge1$ constraints, and it is
satisfiable if and only if $H$ is. \Cref{prop:compiler} shows that $F=\Phi_{P,e}$ is an exact
3-CNF, satisfiable if and only if $H$ is, with $\beta(F)\le2^{-e}$ and $2^e\le M\le1024(b+1)2^e$, and
\cref{cor:compiler} gives $M\beta(F)\le1024(b+1)\le\Delta e$, since $\Delta D\ge1$. As $M\ge2^e$, we
have $e\le\log_2(M+2)$, so $\beta(F)\le\Delta\log_2(M+2)/M$, and $F$ is a YES instance if $H$ is
satisfiable and a NO instance otherwise.

By \cref{lem:time}(vi), $F$ is computed in time $\bigl(|H|+b\,2^{3g}+(b+1)2^e\bigr)^{O(1)}$. Here
$b\,2^{3g}\le m\,2^{3\sqrt m+3}$ and $(b+1)2^e\le3\sqrt m\,2^{3072D\sqrt m}$, since
$b+1\le\sqrt m+2\le3\sqrt m$, so the construction takes time $|H|^{O(1)}2^{O_\Delta(\sqrt m)}$.
Moreover $M+2\le2048(b+1)2^e$, so
\[
\log_2(M+2)\le11+\log_2(3\sqrt m)+3072D\sqrt m\le(14+3072D)\sqrt m=c_\Delta\sqrt m,
\]
using $\log_2(3\sqrt m)\le2+\sqrt m$ and $1\le\sqrt m$. The algorithm therefore runs on $F$ in time
at most $2^{Ac_\Delta^{2-\delta}m^{1-\delta/2}}$, and its answer decides $H$. Altogether 3-SAT is
decided in time $|H|^{O(1)}2^{O_\Delta(m^{1-\delta/2}+\sqrt m)}$, which is
$2^{O((n+m)^{\max\{1-\delta/2,1/2\}})}$ for $n+m\ge1$ as in the proof of \cref{cor:sh-budget}.
Since $\max\{1-\delta/2,1/2\}<1$, this contradicts SH.
\end{proof}

By \cref{rem:time} the procedure solves the law budget problem in time
$O(\log(C+2))+(M+1)^{O(C+1)}$, and for
fixed $\Delta>0$ it solves $\mathrm{SAT}_{\mathrm{law}}[\Delta\log_2(M+2)/M]$ in time
$2^{O_\Delta((\log M)^2)}$. Under SH, \cref{cor:sh-budget} shows that the exponent $O(C+1)$ of $M$
cannot be replaced by $O(C^{1-\varepsilon}+1)$ for a fixed $\varepsilon\in(0,1]$, even together with a
factor $2^{O(C^a+1)}$ for a fixed $a>0$, and \cref{cor:sh-log} shows that the exponent $(\log M)^2$
cannot be replaced by $(\log M)^{2-\delta}$ for a fixed $\delta\in(0,2)$. These corollaries do not exclude an algorithm with
running time $g(C)M^{o(C)}$ for an arbitrary computable $g$, or one with running time
$2^{o((\log M)^2)}$ at logarithmic budget. The MIT Hardness Group note that lower bounds derived
from SH cannot distinguish logarithmic factors in the exponent \cite{MIT2026}.

\section{Formalisation}\label{sec:formal}

\Cref{thm:search,thm:sat,thm:clique,thm:slow,thm:vector}, the compiler guarantees, the additional
search and bias bounds, the numerical gate counts, \cref{cor:budget} and \cref{prop:grouped} are formalised in Lean~4, version
4.33.1, with Mathlib at revision \texttt{0df444a360eaa60ab8c11dca51a86af692955474}, together with the
definitions and lemmas of \cref{sec:defs,sec:search,sec:compiler,sec:da,sec:reductions}. Several
intermediate consequences of formalised declarations are derived in the text, as listed at the end
of this section. The remarks, among them \cref{rem:uniform,rem:time}, \cref{lem:time}, and the
results of \cref{sec:complexity} that rest on it, namely \cref{thm:budget}, \cref{cor:hard}, the
transfer at the beginning of \cref{sec:sh} and
\cref{cor:sh-budget,cor:sh-log}, are not formalised. The development has two parts. Both were produced under the author's direction, with
the assistance described at the end of the paper.

The first part consists of two batches of the repository \cite{clarelab2026math}, published by the
author under the name clareLab, at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{633a3193}}. Batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0004}{\texttt{B0004}} is a standalone Lake
project. Its file \texttt{B0004/Statements/Algorithm.lean} states \cref{thm:search} as the
proposition \texttt{SmallBiasSearch}, the file \texttt{B0004/Statements/Main.lean} states
\cref{thm:sat,thm:clique,thm:slow} and \cref{prop:compiler} as \texttt{SmallBiasHardness},
\texttt{CliqueToLogBias}, \texttt{CliqueToSlowBias} and \texttt{CompilerCSP}, and the file
\texttt{B0004/Statements/Vector.lean} states \cref{thm:vector} and \cref{prop:daexc} as
\texttt{VectorToSparse} and \texttt{CompilerExceptions}. These statements use the definitions in
\texttt{B0004/Statements/Basic.lean} and the constructions in
\texttt{B0004/Statements/Construction.lean}. The file \texttt{B0004/Verify.lean} proves them under
the names \texttt{R0015}, \texttt{R0012}, \texttt{R0013}, \texttt{R0014}, \texttt{CompilerCSP\_holds},
\texttt{R0016} and \texttt{CompilerExceptions\_holds}, from the proofs \texttt{smallBiasSearch},
\texttt{smallBiasHardness}, \texttt{cliqueToLogBias}, \texttt{cliqueToSlowBias},
\texttt{compilerCSP}, \texttt{vectorToSparse} and \texttt{compilerExceptions}, and prints the axioms
on which they depend. Batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0024}{\texttt{B0024}} is a standalone Lake
project that carries a copy of the files of batch \texttt{B0004} on which it depends. Its file
\texttt{B0024/Statements/Main.lean} defines the grouped system and states \cref{prop:grouped} as
the proposition \texttt{GroupedReduction}. The file \texttt{B0024/Verify.lean} proves it under the
name \texttt{R0064} from the proof \texttt{grouped} of \texttt{B0024/Grouping.lean}, which also
proves the satisfiability of the grouped system as \texttt{groupCSP\_sat}. The two batches contain
the definitions, lemmas, propositions, theorems and corollaries of
\cref{sec:defs,sec:search,sec:compiler,sec:da,sec:reductions} other than the four named in the next
paragraph, with two qualifications. The numerical values of the counts in \cref{lem:gate}(iii) are
proved in the project of this paper, and some printed statements differ from the batch declarations
in the ways listed at the end of this section.

The second part consists of two Lake projects of the repository of this paper \cite{li2026math},
one for each batch, since batch \texttt{B0024} carries its copy of the files of batch \texttt{B0004}
under the same module names. The project
\href{https://github.com/yifen9/math/tree/main/papers/P0008/lean}{\texttt{papers/P0008/lean}}
requires batch \texttt{B0004} at the commit above. Its file
\texttt{P0008/Theorems.lean} derives \cref{thm:search} as \texttt{thm\_search} from \texttt{R0015},
\cref{thm:sat} as \texttt{thm\_sat} from \texttt{R0012}, \cref{thm:clique} as \texttt{thm\_clique}
from \texttt{R0013}, \cref{thm:slow} as \texttt{thm\_slow} from \texttt{R0014}, \cref{thm:vector}
as \texttt{thm\_vector} from \texttt{R0016}, and \cref{prop:compiler,prop:daexc} as
\texttt{prop\_compiler} and \texttt{prop\_daexc} from \texttt{CompilerCSP\_holds} and
\texttt{CompilerExceptions\_holds}, each by a one-line derivation. The file
\texttt{P0008/Additions.lean} proves the statements that this paper adds, as printed and with no
further hypothesis. These are \cref{prop:calls} as \texttt{prop\_calls}, \cref{lem:complete} as
\texttt{lem\_complete}, \cref{cor:real} as \texttt{cor\_real} and \cref{cor:compiler} as
\texttt{cor\_compiler}. The file \texttt{P0008/Budget.lean} proves \cref{cor:budget} as
\texttt{cor\_budget}, about the batch's own clique map \texttt{reduceClique} at $a=0$, and the numerical
gate counts of \cref{lem:gate} as \texttt{lem\_gate\_counts} by a computation checked by the kernel.
In the batch the argument of \cref{lem:complete} is part of the proof of
\texttt{smallBiasSearch} with $3C$ in place of $K$, and \texttt{lem\_complete} reproduces it for
every $K$. The averaging step of the batch takes a natural constant, so \texttt{cor\_real} proves
it again for a real one. The project
\href{https://github.com/yifen9/math/tree/main/papers/P0008/lean-grouped}{\texttt{papers/P0008/lean-grouped}}
requires batch \texttt{B0024} at the same commit. Its file \texttt{P0008Grouped/Theorems.lean}
derives \cref{prop:grouped} as \texttt{prop\_grouped} from \texttt{R0064}, and the satisfiability of
the grouped system as \texttt{prop\_grouped\_system} from \texttt{groupCSP\_sat}, each by a one-line
derivation. Both projects use the same versions of Lean and Mathlib as the batches. The files
\texttt{P0008/Verify.lean} and \texttt{P0008Grouped/Verify.lean} print the axioms on which the
thirteen theorems of the first project and the two theorems of the second depend, which are
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, the same three on which the
seven theorems of \texttt{B0004/Verify.lean} and the theorem of \texttt{B0024/Verify.lean} depend.

The Lean definitions differ from the text in encoding only.
\begin{itemize}
\item Literals are pairs in $V\times\mathrm{Bool}$, a clause is a finite set of literals and a CNF
formula is a finite set of clauses, so repeated clauses are merged and $M=|F|$ counts distinct
clauses. The input of \cref{thm:sat} is a list of maps from $\mathrm{Fin}\,3$ to
$\mathrm{Fin}\,n\times\mathrm{Bool}$, so repeated and complementary literals and repeated clauses
are allowed, and $m$ counts clauses with multiplicity.
\item The biases are taken over the variables that occur in $F$, with models in
$\vars(F)\to\mathrm{Bool}$, and the pairwise biases range over ordered pairs of distinct variables.
For an unsatisfiable formula the definition divides by $|\Models(F)|=0$, and Lean's convention
$t/0=0$ makes all biases $0$. This is the convention of \cref{def:bias}. Suprema over empty index
sets are $0$.
\item In \cref{thm:search} the constant $C$ is a natural number and $C/M$ is real division, equal
to $0$ when $M=0$. In \cref{cor:real} the constant $\Delta$ is real, and $\lfloor3\Delta\rfloor$ is
Mathlib's floor to a natural number. The set $V$ is an arbitrary type with decidable equality. The oracle is an
arbitrary function from finite sets of pairs (finite set of variables, right-hand side) to optional
assignments $V\to\mathrm{Bool}$, and admissibility constrains it on solvable systems only. The
procedure \texttt{solveA} is the union over the finite set \texttt{candidates} of the results of one
oracle application per candidate, and it returns the set of all models found. The Lean statement
bounds the cardinality of \texttt{candidates}. No cost model is formalised, and the identification
of this cardinality with the number of oracle calls refers to an implementation that evaluates the
oracle once per candidate. The finite set \texttt{candidates} is defined by
filtering the full power set of $\Pairs(F)$, so a literal execution of the Lean definition would
inspect $2^{|\Pairs(F)|}$ subsets. This affects only the running time of such an execution, and
\cref{rem:time} uses a direct enumeration instead.
\item In \cref{thm:sat,thm:clique} the parameter $a$, and in \cref{thm:slow} the function $h$, are
existentially quantified. In \cref{thm:slow} non-decreasing means Mathlib's \texttt{Monotone}, and
unboundedness is a hypothesis $\mathtt{hf}$ stating that $f$ takes values at least $c$ for every $c$. The
map depends on $f$ through \texttt{Nat.find} applied to $\mathtt{hf}$ at $1024(k^2+1)$, which is
$M^\ast_k=f^-(1024(k^2+1))$.
\item In \cref{thm:clique,thm:slow} the graph is a simple graph on $\mathrm{Fin}\,N$ with decidable
adjacency, a $k$-clique has exactly $k$ vertices, and $k=0$ and $k>N$ are allowed. In
\cref{thm:vector} the columns form a list, so repeated columns are allowed, and $\Yes(k)$ asks for a
set of at most $k$ column indices. Exceptional clauses are counted for assignments of the whole
variable type of the compiled formula, and the count depends only on the values on $\vars(F)$.
\item Constraint systems use finite sets of natural numbers as allowed sets, and words $u\ge2^w$ are
ignored by the satisfaction condition. The variables of $P_{G,k}$ are indexed through
\texttt{finProdFinEquiv} instead of pairs $(s,t)$, and the gate bits of a gate are indexed by
$\mathrm{Fin}\,9$ with $z_{i,j}$ at index $3i+j$.
\item In \cref{prop:grouped} the number $g$ is \texttt{groupSize}, the quotient of $m+b-1$ by $b$
in the natural numbers, which equals $\lceil m/b\rceil$ for $b\ge1$. The instance $H$ is a list of
clauses as in \cref{thm:sat}, and for $m=0$ the constraints have no slots.
\end{itemize}

Some finite facts are decided by computation in Lean and proved by hand in this paper. The kernel
property of \cref{lem:kernel} is checked by \texttt{decide} over twelve explicit vectors of nine
bits, and the paper gives a structural proof with the arrays $Z_i$ and $Z^\nu_{i,i'}$. The batch uses the counts of \cref{lem:gate} symbolically. It proves that
the two inactive counts are equal and positive, that the permitted active count is positive, that
the forbidden active count is $0$, and that the two triple-parity counts are equal and positive. The
numerical values $\cnt(0,0)=\cnt(0,1)=32$, $\cnt(1,0)=8$, $\cnt(1,1)=0$ and the count of four
triples of each parity are proved in the paper's project as \texttt{lem\_gate\_counts}, and the paper
also computes them by listing the admissible rows. The numerical fibre sizes of \cref{lem:fibre} and
\cref{lem:active} combine the symbolic batch statements with these values. The identity of \cref{lem:identity}, the parity property of
\cref{lem:exactclause}(i), the property of \cref{lem:xor}(iii) and the counts of satisfied literals
in \cref{lem:excompile} are case checks in Lean, which the paper replaces by short arguments. The
size estimates of \cref{lem:dasize} and of \cref{thm:vector}(v) are closed by arithmetic decision
procedures in Lean, and the explicit intermediate bounds $12+606Qm$ and
$12+150kD+174k+12d+12dkD$ are the paper's reconstruction of the same bounds. The Lean statement
\texttt{cut\_exists} of \cref{lem:cut} does not state $\nu_1\ne\nu_2$, which follows from the other
two properties. Some entries of \cref{app:lean} are consequences of the listed declarations
rather than declarations of exactly the printed form. The uniqueness in \cref{lem:onehot} follows
from the indicator equations of \texttt{one\_hot}, the equality of \cref{lem:ab} is established
inside the proof of \texttt{actBound}, and the bound $|\vars(F)|\le3|F|$ of \cref{lem:size}(iii) is
stated by \texttt{vars\_card\_le} for the variable type of the compiler. The declarations behind
\cref{lem:bsol}(ii) assume a well-formed system, as the printed lemma does.

The following printed statements are derived in the text from the listed declarations and are not
declarations of exactly the printed form.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item In \cref{lem:gate}(ii), \texttt{gateLocal\_true\_true} proves that the active case with
$b'=1$ is impossible. The classification of every active row as $(0,0,1)$ or $(1,1,1)$ is not
stated by it or by \texttt{lem\_gate\_counts}, and the paper derives it by listing the odd rows.
\item The uniqueness in \cref{lem:ring}(i) and the bijection $\Theta$ of \cref{lem:bsol}(ii) are
distributed over the lifting lemmas of \texttt{B0004/Rings.lean} and the bijective summation proof
\texttt{sum\_lift}. No equivalence named $\Theta$ is exported.
\item The equality of the image with the whole logical solution set in \cref{lem:fibre}(i)
combines \texttt{logSol\_of\_bsol} with the positivity of the individual fibre counts.
\item In \cref{lem:ringstructure}, \texttt{RingOK} records the owner and injectivity conditions.
The classification of groups as copy triples or gate triples also uses the definition
\texttt{System.rings}.
\item In \cref{lem:label}, \texttt{word\_eq} expresses the word through \texttt{bxor}, and the
symmetry of the word also uses \texttt{bxor\_comm} of \texttt{B0004/Address.lean}.
\item The simultaneous reconstruction of $A$ and of the target equation in \cref{lem:vec}(i) is
assembled inside the proof of \texttt{vec\_logSol\_iff}, together with \texttt{vdecode\_side} and
\texttt{tgt\_xor}.
\end{enumerate}
\Cref{app:lean} gives the correspondence between the numbered statements and the Lean declarations.

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=\arabic*.]
\item Under SH the promise problem is not NP-hard under polynomial-time many-one reductions whenever
$M\beta_\ast(M)=M^{o(1)}$ for a bound with $\lfloor3M\beta_\ast(M)\rfloor$ computable in polynomial
time. A reduction from 3-SAT running in polynomial time produces formulas with $|F|\le(n+m+2)^c$
for a constant $c$. For every $\eta>0$ the budget is then at most $M^\eta+O_\eta(1)\le
(n+m+2)^{c\eta}+O_\eta(1)$, and composing the reduction with the procedure of \cref{rem:time} at
$K=\lfloor3M\beta_\ast(M)\rfloor$, which suffices by \cref{cor:real}, decides 3-SAT in time $2^{O_\eta((n+m+2)^{c\eta}\log_2(n+m+2))}$,
which for $\eta=1/(2c)$ contradicts SH. \Cref{cor:hard} gives NP-hardness at budget $M^\varepsilon$.
At polylogarithmic budgets NP-hardness would put NP in quasi-polynomial time. Can NP-hardness at a
budget between $(\log M)^{O(1)}$ and $M^{o(1)}$ be excluded under a hypothesis weaker than SH?
\item Can the exponents be improved? The procedure uses $(M+1)^{O(C+1)}$ work, and
$2^{O_\Delta((\log M)^2)}$ work at budget $\Delta\log_2(M+2)$. Under SH, \cref{cor:sh-budget}
excludes $2^{O(C^a+1)}(M+2)^{O(C^{1-\varepsilon}+1)}$ for fixed $a>0$ and $0<\varepsilon\le1$, and
\cref{cor:sh-log} excludes $2^{O((\log M)^{2-\delta})}$ for fixed $\delta\in(0,2)$, and an algorithm with running time $g(C)M^{o(C)}$ for a computable $g$,
or $2^{o((\log M)^2)}$ at logarithmic budget, is not excluded. Molter derives running-time lower
bounds that were historically based on the exponential time hypothesis from FPT${}\ne{}$W[1]
\cite{Molter2026}. Does FPT${}\ne{}$W[1] alone exclude a running time $g(C)M^{o(C)}$ for the budget
problem?
\item The procedure uses the single and the pairwise moments, and not-all-equal satisfiability
shows that unbiased single marginals alone do not help (\cref{sec:related}). Does a bound on the
pairwise moments alone, without a bound on the single moments, make satisfiability polynomial for
each bounded budget?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Files under \texttt{B0004/} and \texttt{B0024/} belong to batches \texttt{B0004} and \texttt{B0024}
of \cite{clarelab2026math}, and a path such as \texttt{B0004/Verify.lean} denotes the file
\texttt{batches/B0004/B0004/Verify.lean}. Files under \texttt{P0008/} belong to the directory
\texttt{papers/P0008/lean} and files under \texttt{P0008Grouped/} to the directory
\texttt{papers/P0008/lean-grouped} of \cite{li2026math}.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:search}] \path{Statements.SmallBiasSearch}, \path{R0015}, \path{smallBiasSearch}, \path{thm_search}, in \path{B0004/Statements/Algorithm.lean}, \path{B0004/Verify.lean}, \path{B0004/AlgorithmA.lean}, \path{P0008/Theorems.lean}
\item[\cref{thm:sat}] \path{Statements.SmallBiasHardness}, \path{R0012}, \path{smallBiasHardness}, \path{thm_sat}, in \path{B0004/Statements/Main.lean}, \path{B0004/Verify.lean}, \path{B0004/Theorems.lean}, \path{P0008/Theorems.lean}
\item[\cref{thm:clique}] \path{Statements.CliqueToLogBias}, \path{R0013}, \path{cliqueToLogBias}, \path{thm_clique}, in \path{B0004/Statements/Main.lean}, \path{B0004/Verify.lean}, \path{B0004/Theorems.lean}, \path{P0008/Theorems.lean}
\item[\cref{thm:slow}] \path{Statements.CliqueToSlowBias}, \path{R0014}, \path{cliqueToSlowBias}, \path{thm_slow}, in \path{B0004/Statements/Main.lean}, \path{B0004/Verify.lean}, \path{B0004/Theorems.lean}, \path{P0008/Theorems.lean}
\item[\cref{thm:vector}] \path{Statements.VectorToSparse}, \path{R0016}, \path{vectorToSparse}, \path{thm_vector}, in \path{B0004/Statements/Vector.lean}, \path{B0004/Verify.lean}, \path{B0004/VectorFinal.lean}, \path{P0008/Theorems.lean}
\item[\cref{cor:budget}] \path{cor_budget}, in \path{P0008/Budget.lean}
\item[\cref{def:cnf}] \path{Lit}, \path{Clause}, \path{CNF}, \path{CNF.Holds}, \path{CNF.Sat}, \path{CNF.vars}, \path{CNF.ext}, \path{CNF.models}, \path{Sol}, in \path{B0004/Statements/Basic.lean}, \path{B0004/Bridge.lean}
\item[\cref{def:exact}] \path{CNF.Exact3}, in \path{B0004/Statements/Basic.lean}
\item[\cref{def:bias}] \path{sgn}, \path{CNF.corr1}, \path{CNF.corr2}, \path{CNF.beta}, in \path{B0004/Statements/Basic.lean}
\item[\cref{def:law}] \path{CNF.IsLaw}, \path{CNF.lawBeta}, \path{CNF.NearYes}, in \path{B0004/Statements/Algorithm.lean}
\item[\cref{def:exc}] \path{ntrue}, \path{CNF.exceptions}, \path{CNF.SparseSat}, in \path{B0004/AlgorithmA.lean}, \path{B0004/Statements/Vector.lean}
\item[\cref{def:oracle}] \path{EqHolds}, \path{Admissible}, in \path{B0004/Statements/Algorithm.lean}
\item[\cref{def:alg}] \path{exceptionPairs}, \path{candidates}, \path{parityRHS}, \path{system}, \path{solveA}, in \path{B0004/Statements/Algorithm.lean}
\item[\cref{def:sat3}] \path{SAT3}, \path{SAT3.Sat}, in \path{B0004/Statements/Basic.lean}
\item[\cref{def:csp}] \path{CSP}, \path{CSP.Sat}, in \path{B0004/Statements/Construction.lean}
\item[\cref{def:problems}] \path{HasClique}, \path{VecInst}, \path{VecInst.Yes}, in \path{B0004/Statements/Basic.lean}, \path{B0004/Statements/Vector.lean}
\item[\cref{def:system}] \path{Gate}, \path{System}, \path{xorL}, \path{LogOK}, \path{GateOK}, \path{LogSol}, \path{SysOK}, in \path{B0004/Statements/Construction.lean}, \path{B0004/Base.lean}, \path{B0004/Fiber.lean}, \path{B0004/Structure.lean}
\item[\cref{def:ring}] \path{ParityRing}, \path{ParityRing.len}, \path{ParityRing.pos}, \path{ParityRing.next}, \path{ParityRing.rhsAt}, \path{xorCNF}, \path{uAt}, \path{pfx}, in \path{B0004/Statements/Construction.lean}, \path{B0004/Rings.lean}
\item[\cref{def:compile}] \path{Base}, \path{master}, \path{gbit}, \path{System.rings}, \path{Phase}, \path{ringCNF}, \path{System.gateCNF}, \path{System.compile}, \path{lam}, \path{gz}, \path{BSol}, in \path{B0004/Statements/Construction.lean}, \path{B0004/Base.lean}
\item[\cref{def:GL}] \path{par3}, \path{gv}, \path{ClauseOK}, \path{GateLocal}, \path{cnt}, \path{pcnt}, in \path{B0004/Gate.lean}
\item[\cref{def:da}] \path{Sym}, \path{label}, \path{bxor}, \path{predPos}, \path{lastPos}, \path{prefixEq}, \path{prefixGate}, \path{daSystem}, \path{reduceCSP}, \path{encode}, \path{word}, \path{Valid}, in \path{B0004/Statements/Construction.lean}, \path{B0004/Address.lean}
\item[\cref{def:frontends}] \path{satCSP}, \path{satLevel}, \path{reduceSAT}, \path{bitsFor}, \path{pairScope}, \path{unaryWords}, \path{edgeWords}, \path{cliqueCSP}, \path{cliqueLevel}, \path{reduceClique}, \path{slowLevel}, \path{reduceSlow}, \path{VSym}, \path{vPrefixEq}, \path{vPrefixGate}, \path{vecSystem}, \path{reduceVec}, in \path{B0004/Statements/Construction.lean}, \path{B0004/Statements/Vector.lean}
\item[\cref{lem:sound}] \path{solveA_sound}, in \path{B0004/AlgorithmA.lean}
\item[\cref{lem:cand}] \path{exceptionPairs_card}, \path{candidates_card}, in \path{B0004/AlgorithmA.lean}
\item[\cref{prop:calls}] \path{prop_calls}, in \path{P0008/Additions.lean}
\item[\cref{lem:exactclause}] \path{parity_triple}, \path{parity_iff}, \path{false_unique}, \path{other_lit}, \path{ntrue_le}, \path{ntrue_pos_iff}, in \path{B0004/AlgorithmA.lean}
\item[\cref{lem:identity}] \path{identity_triple}, in \path{B0004/AlgorithmA.lean}
\item[\cref{lem:expect}] \path{exc_expect}, in \path{B0004/AlgorithmA.lean}
\item[\cref{lem:sparsemodel}] \path{exist_good}, in \path{B0004/AlgorithmA.lean}
\item[\cref{lem:complete}] \path{lem_complete}, in \path{P0008/Additions.lean}
\item[\cref{cor:real}] \path{cor_real}, in \path{P0008/Additions.lean}
\item[\cref{lem:xor}] \path{xorCNF_holds}, \path{xorCNF_card}, \path{xorCNF_exact}, \path{xor_clause_not_two}, in \path{B0004/Local.lean}, \path{B0004/Exceptions.lean}
\item[\cref{lem:ring}] \path{ringEqs_lift}, \path{ringEqs_phase}, \path{ringEqs_par}, \path{sum_lift}, \path{pfx_len}, in \path{B0004/Rings.lean}, \path{B0004/Base.lean}
\item[\cref{lem:gate}] \path{even_clauses}, \path{gateLocal_true_true}, \path{cnt_false}, \path{cnt_true_true}, \path{cnt_false_pos}, \path{cnt_true_false_pos}, \path{pcnt_eq}, \path{pcnt_pos}, \path{lem_gate_counts}, in \path{B0004/Gate.lean}, \path{P0008/Budget.lean}
\item[\cref{lem:bsol}] \path{ringPar_iff}, \path{mem_BSol}, \path{compile_holds}, \path{sol_compile}, \path{sum_sol_split}, \path{sum_sol_base}, \path{card_sol_compile}, in \path{B0004/Base.lean}, \path{B0004/Physical.lean}
\item[\cref{lem:fibre}] \path{card_fiber}, \path{logSol_of_bsol}, \path{card_BSol_filter}, \path{bsol_nonempty_iff}, \path{lem_gate_counts}, in \path{B0004/Fiber.lean}, \path{B0004/Exceptions.lean}, \path{P0008/Budget.lean}
\item[\cref{lem:shareflip}] \path{lam_shareFlip}, \path{gz_shareFlip}, \path{sum_share_zero}, in \path{B0004/Fiber.lean}
\item[\cref{lem:kernel}] \path{Kern}, \path{kern_exists}, in \path{B0004/Gate.lean}
\item[\cref{lem:gateflip}] \path{gateLocal_flip}, \path{sum_gate_bound}, in \path{B0004/Gate.lean}, \path{B0004/Fiber.lean}
\item[\cref{def:actbound}] \path{ActBound}, in \path{B0004/Bounds.lean}
\item[\cref{lem:small}] \path{small_bound}, in \path{B0004/Bounds.lean}
\item[\cref{lem:cut}] \path{cut_exists}, in \path{B0004/Structure.lean}
\item[\cref{lem:ringstructure}] \path{RingOK}, \path{rings_ok}, \path{ringOK_len_pos}, \path{comp_get}, \path{pos_inj}, in \path{B0004/Structure.lean}
\item[\cref{lem:interval}] \path{interval_bound}, in \path{B0004/Bounds.lean}
\item[\cref{prop:moments}] \path{phase_zero}, \path{phys_moments}, in \path{B0004/Physical.lean}
\item[\cref{lem:bridge}] \path{sum_sol}, \path{card_sol}, \path{beta_le}, \path{beta_nonneg}, in \path{B0004/Bridge.lean}
\item[\cref{lem:size}] \path{compile_exact}, \path{card_phase}, \path{ringLen_eq}, \path{card_compile_le}, \path{gatebits_le_vars}, \path{vars_card_le}, in \path{B0004/Size.lean}
\item[\cref{lem:excompile}] \path{gcl}, \path{gate_counts}, \path{gcl_inj}, \path{gcl_count}, \path{exceptions_compile}, in \path{B0004/Exceptions.lean}
\item[\cref{prop:compiler}] \path{Statements.CompilerCSP}, \path{CompilerCSP_holds}, \path{compilerCSP}, \path{compiler_facts}, \path{compile_exact3}, \path{compile_moments}, \path{compile_beta}, \path{compile_beta_zero}, \path{prop_compiler}, in \path{B0004/Statements/Main.lean}, \path{B0004/Verify.lean}, \path{B0004/Theorems.lean}, \path{B0004/SizeDA.lean}, \path{B0004/Compiler.lean}, \path{P0008/Theorems.lean}
\item[\cref{prop:daexc}] \path{Statements.CompilerExceptions}, \path{CompilerExceptions_holds}, \path{compilerExceptions}, \path{prop_daexc}, in \path{B0004/Statements/Vector.lean}, \path{B0004/Verify.lean}, \path{B0004/DAExceptions.lean}, \path{P0008/Theorems.lean}
\item[\cref{cor:compiler}] \path{cor_compiler}, in \path{P0008/Additions.lean}
\item[\cref{lem:daok}] \path{sysOK_da}, \path{sysOK_vec}, in \path{B0004/Assembly.lean}, \path{B0004/VectorLogic.lean}
\item[\cref{lem:onehot}] \path{one_hot}, in \path{B0004/Logic.lean}
\item[\cref{lem:decode}] \path{encode_logOK}, \path{encode_gateOK}, \path{encode_inj}, \path{decode_side}, \path{decode}, \path{logOK_one}, \path{logSol_eq}, \path{encode_injOn}, in \path{B0004/Logic.lean}, \path{B0004/Decode.lean}, \path{B0004/Assembly.lean}
\item[\cref{lem:label}] \path{card_label}, \path{card_label_pred}, \path{card_xor_pred}, \path{word_eq}, \path{card_PrW_snd}, \path{bxor_comm}, in \path{B0004/Count.lean}, \path{B0004/Address.lean}
\item[\cref{lem:addr}] \path{PrW}, \path{Pr}, \path{VSet}, \path{card_PrW_fst}, \path{card_PrW}, \path{valid_iff}, \path{card_piFinset_split}, \path{card_VSet_filter}, in \path{B0004/Count.lean}
\item[\cref{lem:active}] \path{da_active}, \path{gates_prod}, \path{K_const}, \path{Kda}, \path{lem_gate_counts}, in \path{B0004/DAExceptions.lean}, \path{B0004/Assembly.lean}, \path{P0008/Budget.lean}
\item[\cref{lem:ab}] \path{logSol_act}, \path{act_cases}, \path{card_logSol_filter}, \path{actBound}, in \path{B0004/Assembly.lean}
\item[\cref{lem:dasat}] \path{vset_nonempty_iff}, \path{Kda_pos}, \path{compile_sat}, in \path{B0004/Compiler.lean}
\item[\cref{lem:dasize}] \path{gates_length}, \path{gates_sum_le}, \path{prefix_len}, \path{bucket_len}, \path{payload_len}, \path{look_len}, \path{body_le}, \path{eqs_sum_le}, \path{compile_card_le}, \path{compile_card_ge}, in \path{B0004/SizeDA.lean}
\item[\cref{lem:satfront}] \path{bits3}, \path{satCSP_len}, \path{bits3_spec}, \path{satCSP_sat}, in \path{B0004/Front.lean}
\item[\cref{lem:cliquefront}] \path{cliqueCSP_len}, \path{testBit_pair}, \path{eq_of_low_bits}, \path{lt_bits}, \path{cliqueCSP_sat}, in \path{B0004/Front.lean}
\item[\cref{lem:ineq}] \path{rpow_bound}, \path{log_bound}, \path{slow_bound}, in \path{B0004/Theorems.lean}
\item[\cref{prop:grouped}] \path{Statements.GroupedReduction}, \path{R0064}, \path{groupSize}, \path{groupClause}, \path{groupScope}, \path{groupWords}, \path{groupCSP}, \path{reduceGrouped}, \path{grouped}, \path{groupCSP_sat}, \path{prop_grouped}, \path{prop_grouped_system}, in \path{B0024/Statements/Main.lean}, \path{B0024/Verify.lean}, \path{B0024/Grouping.lean}, \path{P0008Grouped/Theorems.lean}
\item[\cref{lem:vec}] \path{tgtEq}, \path{xor_sel}, \path{cval}, \path{cval_zmod}, \path{tgt_xor}, \path{vencode}, \path{parity_group}, \path{sum_S}, \path{vencode_logOK}, \path{vencode_gateOK}, \path{vdecode_side}, \path{vec_logSol_iff}, \path{vec_active}, in \path{B0004/VectorLogic.lean}, \path{B0004/VectorMain.lean}
\end{itemize}
\end{small}

\end{document}